\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,hyperref}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\hypersetup{hidelinks,pdftitle={Two-Server Arithmetic PIR with Quasi-Polylogarithmic Communication},pdfauthor={Runsen Wang}}
\title{Two-Server Arithmetic PIR with Quasi-Polylogarithmic Communication}
\author{Runsen WANG\thanks{\raggedright School of Information Science and Technology, ShanghaiTech University. Email: \href{mailto:wangrs2025@shanghaitech.edu.cn}{\texttt{wangrs2025@shanghaitech.edu.cn}}.}}
\date{}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\gw}{\operatorname{gw}}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\wordval}[1]{\langle #1\rangle}
\allowdisplaybreaks[2]
\begin{document}
\maketitle
\begin{abstract}
We construct a one-round, two-server arithmetic PIR protocol for a database of $N$ field elements with total communication $C(N)$ satisfying $\log C(N)=O(a^2)$, where $a\asymp\log\log N$ and communication is measured in native field elements. A single family of polynomial-size arithmetic circuits, generated uniformly in polynomial time, works over every finite field. Each server's complete query has a distribution independent of the target, and the error probability is at most $2^{-N}$ for every field, database, and target. The construction handles large characteristic through blockwise residue moments with controlled denominators, and small characteristic through native packing of private queries and a bounded Frobenius-span representation of the database. We also obtain $\log C(N)=O(a^2\log a)$ using only polynomial arithmetic gates, with perfect privacy and zero error on every seed. Separately, without a circuit-size bound, we establish a constant-factor communication equivalence between Boolean and all-field arithmetic PIR with negligible error and statistical privacy, without assuming linearity. Ragavan's lower bound transfers to perfectly private, zero-error all-field protocols without division or zero checks; this transfer does not establish the bound in the general model with error and arbitrary native queries.
\end{abstract}

\section{Introduction}
Private information retrieval (PIR) allows a client to retrieve an entry of a database without revealing which entry it reads. In the two-server setting of Chor, Goldreich, Kushilevitz, and Sudan~\cite{cgks}, both servers hold a copy of the database, and neither server should learn the requested index from its own query. Recent results of Ragavan and of Ball, Podolskii, and Prior (BPP)~\cite{ragavan,bpp} bring the communication of ordinary Boolean PIR down to $2^{O((\log\log N)^2)}$ bits. Can the same dependence on $N$ be achieved when the records are arbitrary field elements, rather than bits, and the protocol is not free to choose the field?

The arithmetic PIR model introduced by Applebaum, Ishai, and Shechter (AIS)~\cite[Definitions~2.1--2.3]{ais} makes this question precise. The replicated database is $x\in F^N$ for a finite field $F$, and the client wishes to recover $x_i$. A single family of circuits must work over every finite field. The entries are opaque field elements: the circuits can perform native arithmetic but cannot inspect a binary representation of an entry or assume a particular presentation of $F$. This is why a Boolean PIR protocol, even one using arithmetic internally, does not by itself give an arithmetic PIR protocol of comparable communication. AIS obtain an $O(N^{1/3})$-communication two-server construction~\cite[Section~5.2]{ais}. An earlier construction of Wang~\cite{wang-v6} improves this to $2^{O(\sqrt{\log N\,\log\log N})}$ native elements.

We attain the same quasi-polylogarithmic communication scale, $2^{O((\log\log N)^2)}$ native elements, over all finite fields at once. We work in the full arithmetic model, which permits division, zero-check gates, and independent uniform sampling of field elements in addition to polynomial arithmetic and fair-bit sampling. The original definition permits negligible correctness error and adopts a computational notion of privacy. Our protocol achieves perfect query privacy and has error probability at most $2^{-N}$ for every field, database, and target.

Write $n=\lceil\log_2 N\rceil$ and $a=\lceil\log_2(n+2)\rceil$. All logarithms are base two unless indicated otherwise. We count native field elements across both uploads and both downloads, including coordinates carrying bits. The four widths depend only on $N$. The generator produces the query, common answer, and decoding circuits from $1^N$; the client retains its random inputs for decoding. Perfect privacy means equality of each server's complete marginal query distributions for all targets. Error probabilities are over honest client randomness alone.

\begin{theorem}[Full arithmetic model]\label{thm:quadratic}
There is a deterministic polynomial-time uniform family of polynomial-size arithmetic circuits implementing one-round, two-server PIR for every finite field $F$ and every native database $x\in F^N$. For either server, the law of its complete query is independent of the target. For every $F,x,i$, the probability of an incorrect result is at most $2^{-N}$. Both servers use the same answer circuit, with fixed equal upload widths and fixed equal download widths. Each of the four message lengths is $2^{O(a^2)}$ in native field elements, and in particular
\[
 \log C(N)=O(a^2),\qquad C(N)=2^{O((\log\log N)^2)}.
\]
\end{theorem}

\paragraph{Overview of the construction.}
To obtain the same communication bound over every finite field, we combine two constructions according to the characteristic $p$ of the database field, treating $p>N$ and $p\le N$ separately. In large characteristic, we build on the Fourier support-reduction method of BPP~\cite[Sections~3--4, 6]{bpp}. Its moment identities involve rational coefficients, and these identities can be used in a database field only when the denominators are invertible there. Controlling the number of exceptional primes does not suffice for a protocol that must work in every characteristic. We instead construct the residue moments block by block, with each local Gram determinant smaller than $N$. A single carry correction then ties the blocks together without introducing any prime divisor greater than $N$ into the denominators. Thus the same moment identities are valid in every characteristic $p>N$. The recursion reduces the Fourier support by a constant fraction at each active step, using only single-coordinate masks.

When $p\le N$, the characteristic can be identified by testing a bounded list of native constants. Small characteristic, however, does not imply small field size: the extension degree over $\F_p$ is unrestricted. Rather than find a basis of the whole field, we choose a uniform native element $g$. If its prime-field degree is at least $N$, its first $N$ powers give a dictionary in which an entire Boolean query mask can be packed. Each server recovers its mask using a Moore system and returns a native dot product. The dictionary represents the query, not the database.

If $g$ has smaller degree, we use a different representation: a single header specifies a basis for the Frobenius span of the records whenever that span has dimension at most $2N$. We can then run the same Boolean PIR query on every binary coordinate plane and pack the answers into native elements. This fallback always works when the ambient extension degree is at most $2N$; in larger extensions the low-degree sample event has probability at most $2^{-N}$. Both modes have perfect query privacy, including the mode flag. Their mixture therefore preserves perfect privacy. The possible correctness error is confined to the low-degree event on databases outside the span bound.

\paragraph{Strict arithmetic with zero error.}
Our second construction has an additional $\log a$ factor in the communication exponent, but uses only polynomial arithmetic gates and is correct on every fair-bit seed. Its integer identities give an alternative route to field-uniformity, without detecting the characteristic.

\begin{theorem}[Strict arithmetic, zero error]\label{thm:main}
There is a polynomial-time uniform family of one-round, two-server arithmetic PIR protocols over all finite fields. Each server's complete query has the same distribution for every target, and the client is correct for every fair-bit seed and every database. The servers use a common reply circuit and equal-length replies. The total communication, in native field elements, is
\[
      2^{O((\log\log N)^2\log\log\log N)}=2^{O(a^2\log a)}.
\]
With the client's fair bits supplied as inputs, the circuits use only $0,1,+,-,\times$. For each fixed query, the reply is linear in the database.
\end{theorem}

The strict construction shares its final recovery step with the earlier construction of Wang~\cite[Sections~2--3]{wang-v6}: in both, the client obtains coprime integer multiples of the requested entry and recovers that entry using B\'ezout's identity. Here, however, roots-of-unity probes, integer tables, and a recursion on frequency supports replace bucket-based replies and integer interpolation. Theorem~\ref{thm:quadratic} takes a different route and uses the full arithmetic gate set. The gate restrictions and the correctness guarantees of the two theorems are separate properties; perfect privacy holds in both, and we do not know whether the quadratic exponent can also be attained with zero error on every seed.

\paragraph{Communication without a circuit-size bound.}
The all-field requirement raises a question beyond efficient construction: does field-uniformity itself impose a communication penalty relative to Boolean PIR? If we retain the arithmetic interface but remove the polynomial-size and polynomial-time generation requirements, the answer is no. Theorem~\ref{thm:bridge} transforms an arbitrary one-round Boolean PIR protocol into an all-field arithmetic protocol at constant-factor communication cost, with no linearity assumption. The single-server statistical privacy distance does not increase, and the error grows by at most a polynomial factor plus an exponentially small term. Restriction to $\F_2$ gives the converse. The simulation is a communication equivalence, not an efficient compiler under the original model's computational requirements.

This distinction also matters for lower bounds. A superlogarithmic communication lower bound based solely on field-uniformity in the unrestricted-size model would imply one for ordinary Boolean PIR. For the narrower, perfectly private and zero-error all-field model without division or zero checks, we transfer Ragavan's $\Omega((\log N)^2/\log\log N)$ lower bound. This transfer, discussed in Section~\ref{sec:lower}, does not establish the same bound for the full arithmetic model with negligible error and arbitrary native queries.

\paragraph{Organization.}
Sections~\ref{sec:large-moments} and \ref{sec:large-recursion} establish the large-characteristic branch. Section~\ref{sec:small} handles small characteristic, and Section~\ref{sec:assemble} combines them and proves Theorem~\ref{thm:quadratic}. Section~\ref{sec:bridge} proves the communication equivalence. Sections~\ref{sec:strict-overview}--\ref{sec:communication} and Appendix~\ref{app:generator} prove Theorem~\ref{thm:main} independently. Section~\ref{sec:lower} discusses the lower bounds.

\section{Large characteristic: blockwise residue moments}\label{sec:large-moments}
We will use the Walsh expansion on $\{0,1\}^n$, with $\chi_T(u)=(-1)^{\sum_{i\in T}u_i}$. Throughout this section and Section~\ref{sec:large-recursion}, the field has characteristic $p>N$. All rational coefficients are fixed before the field is chosen. We construct them over $\mathbb Q$ and show that each denominator is a unit in every such characteristic. The resulting identities then hold in every extension of every eligible prime field. We take sufficiently large $N$; the generator's treatment of smaller instances is specified below.

Suppose a parent frequency has support $T$ of size $t$, with a hidden monomial of degree $m$. We seek a large subset $S\subseteq T$, a linear sign probe $z(q)=\sum_{l\in S}\theta_l(-1)^{q_l}$ on the Boolean cube of $S$, and weights $\mu_D$ satisfying
\begin{equation}\label{eq:newmoments}
 \begin{split}
 &\sum_{q\in\{0,1\}^S}\mu_D(q)z(q)^D=1,\\
 &\sum_{q\in\{0,1\}^S}\mu_D(q)Q(q)z(q)^j=0
 \quad(\deg Q\le d,\ 0\le j<D-d),
 \end{split}
\end{equation}
where $D=m+2d\le3n$ and $d$ is a constant fraction of $t$. These are the correlations needed by the BPP flat-product step. The weights are signed algebraic coefficients used to evaluate sums; they are not probabilities from which the client samples. A single Gram matrix on the whole support could have determinants with large prime factors. The following block construction replaces this global condition by many small invertible matrices.

\subsection{Moments on a small residue fiber}
Let $M$ be the smallest power of two strictly larger than $3n$, and set
\[
 b=8\lceil\log_2(8n+2)\rceil,\qquad d_0=\lfloor b/256\rfloor,
 \qquad H=\sum_{j=0}^{d_0}\binom bj.
\]
Choose $\omega\in(\Z/M\Z)^b$, and for each $r\in\Z/M\Z$ let $F_r=\{v\in\{0,1\}^b:\omega\cdot v=r\bmod M\}$. Write $V_r$ for the matrix of all $H$ Walsh characters of degree at most $d_0$, evaluated at the points of $F_r$ (one row per character). Put $G_r=V_rV_r^{\mathsf T}$. We show that the $G_r$ are simultaneously nonsingular for some $\omega$, and have small individual determinants.

For independent uniform coordinates of $\omega$, the residue of each nonzero Boolean vector is uniform. Two distinct nonzero Boolean vectors give pairwise independent residues: the two rows contain a $2\times2$ minor of determinant $1$ or $-1$, since the vectors are distinct and nonzero. This argument works over the composite modulus $M$. Let $\alpha_0=2^b/M$. For a fixed entry of $G_r$ the corresponding product character is a sign. The deterministic zero point contributes mean bias $[r=0]-1/M$ relative to the corresponding entry of $\alpha_0 I$. Pairwise independence bounds the variance, and in fact gives $(2^b-1)(1/M)(1-1/M)$ per residue. Summing the variances and squared biases over $r$, then summing over entries, gives
\begin{equation}\label{eq:grambound}
 \mathbb E_\omega\sum_r\|G_r-\alpha_0 I\|_{\mathrm F}^2
 =H^2 2^b(1-1/M)<\alpha_0^2.
\end{equation}
Here the expectation is over the finite choice of $\omega$, used only to prove existence. For the inequality, the binary entropy bound yields $H\le 2^{h_2(1/256)b}\le 2^{b/16}=O(\sqrt n)$, where $h_2(x)=-x\log x-(1-x)\log(1-x)$. Since $M\le6n$ and $b\ge8\log(8n+2)$, we have $M^2H^2<2^b$. A choice with total squared error below $\alpha_0^2$ has every $G_r$ positive definite: a unit vector in the kernel would give operator norm at least $\alpha_0$ for the deviation. Each matrix is integral, with entries at most $2^b$ in absolute value. Hadamard's inequality gives
\[
 0\le\log(\det G_r)\le H\bigl(b+\tfrac12\log H\bigr)=O(\sqrt n\log n)=o(n)
\]
Thus every $\det G_r<N$ for large $N$, including non-powers of two. We need invertibility of each determinant, not a bound on their product. Enumerating $M^b=2^{O(a^2)}$ weight vectors, forming the matrices on the $2^b=\operatorname{poly}(n)$ points, and checking the displayed norm and determinant inequalities finds a suitable choice deterministically.

Define a vector of weights on $F_r$ by
\[
 \sigma_r=V_r^{\mathsf T}G_r^{-1}e_\emptyset,
\]
where $e_\emptyset$ denotes the coordinate of the constant character. The identity $V_r\sigma_r=e_\emptyset$ gives mass one and vanishing moments on all nonconstant Walsh characters of degree at most $d_0$. These characters span all multilinear Boolean polynomials through degree $d_0$, so the corresponding monomial moments are independent of the residue $r$. The construction is over $\mathbb Q$ and reduces in every characteristic $p>N$ because the determinants are individually smaller than $N$.

\subsection{Linking the residues and correcting the carry}
Take the terminal threshold $t_*=4096b$. For $t\ge t_*$ set $K=\lfloor t/(2b)\rfloor$, $B=Kb$, and take $S$ to be the first $2B$ positions of $T$ in the fixed address order. Its first $B$ positions are $K$ blocks of $b$ raw bits; the remaining $B$ are carry bits. Write these two parts as $v$ and $w'$. In this section $w'$ denotes a Boolean vector, not the mask bit width. For $r\in\{0,\ldots,M-1\}$ put a signed weight $\lambda_r$ on raw assignments by averaging the product weights $\prod_{k=1}^K\sigma_{r_k}$ over all $M^{K-1}$ tuples of residues with $\sum r_k=r\bmod M$. This weight has mass one. For a raw monomial of degree at most
\begin{equation}\label{eq:globald}
 d=K(d_0+1)-1,
\end{equation}
at least one block has degree at most $d_0$. In that block the moment is independent of the local residue. The other residues can consequently be summed freely and the moment is independent of $r$. By linearity, all polynomials of degree at most $d$ have a common moment functional under $\lambda_r$. It is not necessary that this functional agree with the uniform-cube moment.

Use integer representatives of $\omega$ in $[0,M-1]$, and set $W(v)=\sum_k\omega\cdot v_k$ in the integers. On the support of $\lambda_r$, $j=(W(v)-r)/M$ is an integer in $\{0,\ldots,B-1\}$. Spread the mass of $v$ uniformly over the carry strings $w'$ of Hamming weight $j$, obtaining a signed weight $\nu_r$. Give each raw block its weights $\omega$ and each carry position coefficient $-M$. The sign probe on $S$ then satisfies
\[
 z(v,w')=K\sum_{l=1}^b\omega_l-MB-2(W(v)-M|w'|)=c_0-2r
\]
on the support of $\nu_r$, where $c_0$ is the first two terms. This correction converts a congruence into an exact integer value with one additional set of positions.

For a monomial $v^A(w')^E$ with $|A|+|E|\le d$, its conditional moment on the carry layer given $v$ is
\[
 v^A\frac{\binom{(W(v)-r)/M}{|E|}}{\binom B{|E|}}.
\]
Use the polynomial interpretation of the numerator. Each coefficient in its expansion in $r$, after multiplication by $v^A$, is a polynomial of degree at most $|A|+|E|\le d$ in $v$. The raw moment functional is common to all $r$, so the resulting moment under $\nu_r$ is a polynomial in $r$ of degree at most $|E|$. By linearity the moment of any $Q$ with $\deg Q\le d$ is a polynomial of degree at most $d$. Powers in a Boolean monomial can always be reduced to multilinear powers for this moment calculation; this does not impose a Boolean quotient on the later formal residual polynomials.

For $D=m+2d\le3n<M$ set
\begin{equation}\label{eq:diffmeasure}
 \mu_D=\frac{1}{(-2)^D D!}\sum_{r=0}^D(-1)^{D-r}\binom Dr\nu_r.
\end{equation}
The $D$-th forward difference annihilates polynomials of degree below $D$ and takes a degree-$D$ polynomial of leading coefficient $c$ to $D!c$. Thus its normalized value on $(c_0-2r)^D$ is one. The moment of $Qz^j$ is polynomial of degree at most $d+j$, so the other required moments vanish. This proves \eqref{eq:newmoments}. Besides the local determinants, the denominators use only powers of $2$, the modulus $M$, and factors of $B!$ and $D!$ (including the slice weights). All their prime factors are less than or equal to $N$ for sufficiently large $N$. This establishes the simultaneous validity of the moments in every characteristic $p>N$.

Each raw assignment determines a unique tuple of local residues. Its weight is $M^{1-K}\prod_k\sigma_{r_k}(v_k)$. The carry and finite-difference factors can be evaluated explicitly from the assignment; a point outside the specified support has weight zero. Hence the table for each admissible $t,m$ can be generated by scanning $2^{2B}$ points and doing polynomial-in-$n$ bit work per point. Hadamard's bound and the factorial formulas give polynomial-in-$n$ bit length for each rational entry. For $t\ge4b$ we have $K\ge t/(4b)$ and $d_0+1>b/256$, so
\begin{equation}\label{eq:drop-large}
 d+1\ge t/1024.
\end{equation}
In particular the large support will contract by a constant fraction while using a dictionary of single-coordinate masks.

\section{Large characteristic: recursion and circuit generation}\label{sec:large-recursion}
We next give the full recursion, using the above moments in the flat-extension method of BPP \cite[Section~3.4, equations (18)--(24), and Section~6]{bpp}. The cuts and lifts are kept in integer residue space so that neither exact sampling in a chosen prime field nor access to the representation of a native field element is needed.

\subsection{Masks and initialization}
Pad the database by zeros to the Boolean cube and write $f(v)$ for the padded database function. In an odd characteristic put $\widehat f(T)=2^{-n}\sum_v f(v)\chi_T(v)$. The client splits the target as $i=u\oplus\alpha$ with $\alpha$ uniform in $\{0,1\}^n$. The starting coefficient of $\chi_T(u)$ is the formal polynomial
\begin{equation}\label{eq:newinit}
 C^0_T(X)=\widehat f(T)\prod_{l\in T}(1-2X_l).
\end{equation}
On the honest initial labels it gives $f(i)=\sum_T\chi_T(u)C^0_T(\alpha)$. The coefficients may already be native field values, and all future operations on the family $C^j_T$ are linear in these coefficients.

Fix $R=4096a$ and a mask width $w=a^4$; denote the mask modulus by $M_0=2^w$, distinct from the residue modulus $M$ above. At layer $j$ let $\Gamma_j$ be the list of hidden bit labels, initially the $n$ bits of $\alpha$. For every $l\in[n]$ and $\gamma\in\Gamma_j$, sample an independent uniform $w$-bit integer $\beta_{j,l,\gamma}$. Send to the first server the bits of
\[
 y_{j,l,\gamma}=(\beta_{j,l,\gamma}+(-1)^{u_l}x_\gamma)\bmod M_0,
\]
where $x_\gamma$ is the true hidden bit. Send the raw mask bits instead to the second server. The same single-coordinate dictionary serves every support and every shift. Write $h_j=|\Gamma_j|$ and $p_j=nh_j$. The client chooses the first $c_j\in\{0,\ldots,2p_j\}$ different from every $\beta$ and $(\beta+1)\bmod M_0$ in that layer. Assuming $M_0>2p_j$, such a cut exists. For $L_c(v)=v+M_0[v<c]$, the cut gives
\begin{equation}\label{eq:newlift}
 L_{c_j}((\beta+\epsilon)\bmod M_0)=L_{c_j}(\beta)+\epsilon,
 \qquad \epsilon\in\{-1,0,1\}.
\end{equation}
Indeed the only crossing of the cyclic cut in a step of $+1$ occurs when the new residue is $c_j$; for a step of $-1$ it occurs when the old residue is $c_j$. Both are excluded. The new labels are the $w$ raw mask bits and the flag $[\beta<c_j]$ for every mask, together with all the old labels. The formal lifted mask
\[
 B_{j,l,\gamma}(X)=\sum_{v=0}^{w-1}2^vX_{\beta[v]}+M_0X_{[\beta<c_j]}
\]
is linear in the enlarged dictionary; the flag in the subscript names a variable, not a formal comparison. Neither cut nor flag is transmitted. The first server computes one public reply per candidate cut at each layer. The client and second server compute true flags from the seed. This avoids multiplying the numbers of cut choices across layers.

\subsection{A flat extension of a product}
Fix $d$ and set
\[
 \varphi_d(v)=\sum_{k=d+1}^{2d+1}\binom{2d+1}{k}v^k(1-v)^{2d+1-k}.
\]
This integral polynomial is divisible by $v^{d+1}$, and $1-\varphi_d$ by $(1-v)^{d+1}$. Successive division by the monic polynomial $v^2-v$ gives integers $A_e,B_e$ with
\[
 \varphi_d(v)=\sum_{e=0}^d(A_e+B_e v)(v^2-v)^e.
\]
For $m$ factors define $P_m$ to be the product of these expansions with only terms having total index $\sum e_k\le d$. Its degree is at most $D=m+2d$. At any Boolean vector $x$, the full product of $\varphi_d(x_k+Z_k)$ has constant term $\prod_k x_k$ and no terms of degree $1,\ldots,d$ in $Z$. Every deleted term has total degree at least $d+1$ in $Z$, since each $(x_k+Z_k)^2-(x_k+Z_k)$ has zero constant term. Therefore the same property holds for $P_m$. Homogenize to degree $D$ by setting
\begin{equation}\label{eq:newflat}
 P_m^{\mathrm h}(z;y)=
 \sum_{\sum e_k\le d}z^{2(d-\sum e_k)}
 \prod_{k=1}^m(A_{e_k}z+B_{e_k}y_k)(y_k^2-zy_k)^{e_k}.
\end{equation}
There is no division by $z$ in this formula, including when $z=0$. In particular
\begin{equation}\label{eq:newflatnoise}
 P_m^{\mathrm h}(z;zx+V)=z^D\prod_k x_k+
 \sum_{|\nu|>d}g_\nu(x)V^\nu z^{D-|\nu|},
\end{equation}
where $|\nu|\le D$. This holds for Boolean $x$, including repeated labels. The empty product has the same interpretation. For a formal polynomial $C$, let $\mathcal P_m[C](z;y)$ apply \eqref{eq:newflat} linearly to its homogeneous degree-$m$ component, taking one factor per occurrence in each monomial.

\subsection{One support-reduction step}
Let $T$ be active ($t=|T|\ge t_*$); choose $S,d,\theta$ as in Section~\ref{sec:large-moments}, with $T_0=T\setminus S$ and $s=|S|$. For a shift $\tau\in\{0,1\}^S$, the first server forms, for every label,
\begin{align*}
 Y^\tau_\gamma(u,y,c)&=\sum_{l\in S}\theta_l(-1)^{\tau_l}L_c(y_{j,l,\gamma}),\\
 V^\tau_\gamma(X)&=\sum_{l\in S}\theta_l(-1)^{\tau_l}B_{j,l,\gamma}(X).
\end{align*}
The first expression uses only the received offsets and a candidate cut. The second is a formal expression on the enlarged label set, independent of the virtual public address. By \eqref{eq:newlift}, on the honest cut $Y^\tau_\gamma=z(u_S\oplus\tau)x_\gamma+V^\tau_\gamma(x)$. The public quantity for $T$ is
\begin{equation}\label{eq:newpub}
 G_{T,c}(u,y)=\chi_T(u)\sum_{\tau\in\{0,1\}^S}
 \sum_{m=0}^{3n-2t}\mu_{m+2d}(u_S\oplus\tau)
 \mathcal P_m[C^j_T](z(u_S\oplus\tau);Y^\tau(u,y,c)).
\end{equation}
Here the moments and flat-extension coefficients use the current support's $d$. We will maintain $\deg C^j_T\le3n-2t$; thus all required $D=m+2d$ satisfy $D\le3n$.

To define the next formal polynomials, for $J\subseteq S$ set
\begin{equation}\label{eq:newcoeff}
 \begin{split}
 H_{T,J}(X)={}&2^{-s}\sum_{\xi,\tau\in\{0,1\}^S}\chi_{S\setminus J}(\xi)
 \sum_{m=0}^{3n-2t}\mu_{m+2d}(\xi\oplus\tau)\\
 &\quad\cdot\mathcal P_m[C^j_T]\bigl(z(\xi\oplus\tau);\,z(\xi\oplus\tau)X+V^\tau(X)\bigr).
 \end{split}
\end{equation}
In the vector substitution the $X$ multiplied by $z$ is restricted to the old labels. This polynomial is obtained before imposing any bit identities. For honest labels it is precisely the $J$-th Walsh coefficient of $G_{T,c_j}$ after factoring out $\chi_{T_0}(u)$.

For a single monomial, insert \eqref{eq:newflatnoise}. At $J=S$ the leading term has coefficient one by the first identity of \eqref{eq:newmoments}, including the factor $2^{-s}$ from averaging the shifts. At $J\subsetneq S$ the leading term vanishes because the sum over shifts is constant before multiplication by the character. For each error term of \eqref{eq:newflatnoise}, fixing $\tau$ and changing variables $q=\xi\oplus\tau$ gives a Walsh test of degree $|S\setminus J|$, times a sign depending on $\tau$ and a coefficient independent of $q$. Its $z$-exponent is $D-|\nu|<D-d$. The second identity of \eqref{eq:newmoments} eliminates it whenever $|S\setminus J|\le d$. Consequently, on every honest seed,
\begin{equation}\label{eq:newone}
 \chi_T(u) C^j_T(x)=G_{T,c_j}(u,y)-
 \sum_{\substack{J\subseteq S\\ |J|\le s-d-1}}
 \chi_{T_0\cup J}(u)H_{T,J}(x).
\end{equation}
This calculation is only an identity of evaluations on honest bits; we do not assert that the discarded formal coefficients are identically zero on arbitrary virtual inputs.

Initialize all next-layer coefficients to zero. For each active parent add $-H_{T,J}$ to the child $T_0\cup J$ for every $J$ retained in \eqref{eq:newone}. For an inactive parent ($|T|<t_*$), just copy its polynomial. Thus the retained graph is fixed by $N$, regardless of the seed; sums over several parents are ordinary formal polynomial sums. By \eqref{eq:newinit}, the starting degree plus twice the support size is at most $3n$. The substitution in \eqref{eq:newcoeff} has degree at most $m+2d$, and a retained child has size at most $t-d-1$. Hence the invariant $\deg C^j_T+2|T|\le3n$ is preserved. On a retained active edge the support drops by at least $t/1024$ by \eqref{eq:drop-large}. Inactive supports cannot become active. With $R=4096a$, every remaining support is smaller than $t_*$, because $n(1-1/1024)^R\le n\exp(-4a)<1$ for the hypothetical chain with $R$ active edges.

For each layer the first server sends $A_{j,c}=\sum_{T\text{ active}}G_{T,c}$ for every candidate $c$. The second server evaluates $C^R_T$ on its hidden labels and sends one value per $|T|<t_*$. Telescoping \eqref{eq:newone} proves the decoding identity
\begin{equation}\label{eq:newdecode}
 f(i)=\sum_{j=0}^{R-1} A_{j,c_j}+
 \sum_{|T|<t_*}\chi_T(u)C^R_T(x).
\end{equation}
This is an exact identity in every characteristic $p>N$, for every honest seed and every database. All quantities belonging to one server are computed from its own query.

\subsection{Uniform evaluation without enumerating hidden monomials}\label{sec:largegen}
The formal polynomials above can have far too many monomials to list. We instead compute their values by pulling evaluations backward through the fixed retained support graph. The following coefficient-extraction identity makes this possible for all homogeneous degrees at once. For a commutative coefficient algebra $\mathcal A$ over the database field, use
\[
 \Psi(z,y;E)=\sum_{e=0}^d(A_ez+B_e y)(y^2-zy)^e E^e.
\]
For a parent $C$ and values $y_\gamma\in\mathcal A$, evaluate $C$ once at the vector $\bigl(Z\Psi(z,y_\gamma;E)\bigr)_\gamma$ in
\[
 \mathcal A[Z,E]/(Z^{3n+1},E^{d+1}).
\]
The two new formal variables record homogeneous degree and total flat-extension index. By expanding a single monomial and then using linearity, we obtain
\begin{equation}\label{eq:newextract}
 \mathcal P_m[C](z;y)=\sum_{e=0}^d z^{2(d-e)}[Z^m E^e]
 C\bigl((Z\Psi(z,y_\gamma;E))_\gamma\bigr).
\end{equation}
This is the BPP coefficient-vector evaluation, not a simplification on a Boolean cube. In particular, a repeated label contributes repeated polynomial factors; evaluating $X_\gamma^2$ as $X_\gamma$ on virtual inputs would change the recurrence.

For a request to evaluate $C^{j+1}_{T'}$ at any point in such an algebra, enumerate all allowed parents and their local shifts and Fourier points in \eqref{eq:newcoeff}. Reject unreachable edges before any allocations. Each summand is a linear combination of extracted coefficients of one evaluation of $C^j_T$ in an enlarged truncated algebra via \eqref{eq:newextract}; a copy edge calls the predecessor with no added algebra variables. The root public evaluations in \eqref{eq:newpub} are the same requests with the actual $Y^\tau$ at the present candidate cut. Those values are computed by integer bit arithmetic for the lifts, followed by native weighted sums. The moment weights $\mu_D(u_S\oplus\tau)$ can be selected by Boolean equality to the public cube points. Earlier residuals are evaluated formally and do not use earlier true cuts. At the leaves, \eqref{eq:newinit} is a product of affine forms and is evaluated directly, with $\widehat f$ computed using Walsh sums. This implements precisely the defined formal polynomials, by induction on the layer. Coefficient extraction is coordinate projection in the truncated polynomial basis.

Along any active path the sum of the parent sizes is at most $1024n$. For a fixed parent of size $t$, specifying a retained child, the Fourier point, and the shift requires $O(t)$ bits; inactive paths have unique successors. Therefore the number of forward descriptions of retained paths, including an initial support, starting layer, and ending layer, is $2^{O(n)}$. Reverse evaluation for any fixed root has at most that many path prefixes: encode each by its starting support and forward choices. At each node a scan over all $2^n$ potential parents can be charged once to that node; it does not create a recursive call for each rejected parent. Thus the total number of actual requests, even with no sharing, is $2^{O(n)}$. Each added algebra has dimension at most $(3n+1)(n+1)$ over its predecessor, and the depth is $O(a)$. Every request therefore uses coefficient arrays of dimension $n^{O(a)}=2^{O(a^2)}$. Ordinary coefficient-array arithmetic, including naive multiplication and truncation, is polynomial in this dimension. Constructing and reading the entire label vector is also affordable: the number of labels is at most $2^{O(a^2)}$ as counted below. Together with the moment-table construction and a $2^{O(n)}$ factor for all outputs and cuts, this bounds the gate-generation time and size by $2^{O(n)}=N^{O(1)}$. Values in coefficient arrays are references to gates, not expanded rational expressions. The integer constants in the weights are built by doubling and addition; rational constants are evaluated by division, with guards as specified in Section~\ref{sec:assemble}. All denominators of the actual large-characteristic calculation are nonzero. The construction does not need to represent a native database element by bits.

\subsection{Complete queries and physical widths}
The allocation of the full single-coordinate dictionary gives
\[
 h_0=n,\qquad p_j=nh_j,\qquad h_{j+1}=h_j+(w+1)p_j.
\]
The raw seed has $n+w\sum_{j<R}p_j$ fair bits. The first query contains $u$ followed by all the masked residue bits; the second contains $\alpha$ and all raw mask bits. For fixed $i$, the map from seed to first query is a bijection: recover $\alpha$ from $u\oplus i$, undo every residue shift using the already recovered labels, then recompute the layer cut and flags. This determines the next layer's labels, and iteration inverts the entire map on the bit cube. Thus the first query is uniform on its entire fixed bit layout; the second is uniform by construction. Including a fixed role bit does not change privacy.

The logical downloads have lengths $\sum_{j<R}(2p_j+1)$ and $T_r=\sum_{k<t_*}\binom nk$ respectively (terms with $k>n$ vanish). With the role bit and zero padding, write
\begin{equation}\label{eq:rwidth}
 U_r=1+n+w\sum_{j<R}p_j,\qquad
 V_r=\max\left\{\sum_{j<R}(2p_j+1),T_r\right\}.
\end{equation}
Both uploads have length $U_r$ and both downloads have length $V_r$. We have $h_j=n(1+(w+1)n)^j$, $R=O(a)$, and $\log T_r=O(t_*\log(n+1))=O(a^2)$. Consequently $\log U_r,\log V_r=O(a^2)$, and $\log(2p_j)<w$ for all layers at large $N$. The common answer circuit selects the padded answer according to the role bit. The decoder chooses the honest cuts and performs \eqref{eq:newdecode}. If any requisite public size condition fails, the generator uses the direct fixed-query, equal-width database reply instead. The determinant, capacity, and termination checks are finite integer calculations independent of the field and only fail for finitely many sizes. In particular we treat $N=1$ directly.

\section{Small characteristic: private queries and native replies}\label{sec:small}
We now describe a compiler for any one-round Boolean PIR, with finite fair-bit tape, fixed equal upload widths $U_b$ and equal answer widths $b_b$, including a role tag if needed. Its worst database-and-target error is $\epsilon_b$ and the largest pairwise total variation distance of a complete marginal query is $\eta_b$. We can simulate its Boolean circuits over any finite field on the values $0_F,1_F$, using $xy$ for AND, $1-x$ for NOT, and $x+y-2xy$ for XOR. Even a nonlinear answer or decoder can be simulated: there is no assumption that these bit functions extend linearly to native elements. The main upper bound uses a perfectly correct and perfectly private polynomial-time uniform instance of this primitive, described in Section~\ref{sec:assemble}. For now assume the characteristic $p$ is known and $p\le P$, a fixed public cap. In the main theorem $P=N$.

\subsection{A dictionary for the query mask}\label{sec:highsample}
Choose one uniform native $g\in F$, independently of the target and fair bits. Use the first $N-1$ iterates of $p$-Frobenius to test whether $g^{p^j}=g$ for some $1\le j<N$. If no test succeeds, the degree of $g$ over $\F_p$ is at least $N$. The powers $\beta_j=g^{j-1}$, $1\le j\le N$, are then linearly independent over $\F_p$. Choose a uniform binary mask $r\in\{0,1\}^N$, and let $r'=r\oplus e_i$ be its target-bit flip. The logical queries in this mode are
\[
 (g,\textstyle\sum_j r_j\beta_j),\qquad (g,\textstyle\sum_j r'_j\beta_j).
\]
Conditional on any such $g$, the flip is a permutation of the uniform mask, so both complete queries are perfectly private. The following elementary fact is used for unpacking here and below.

\begin{lemma}[Moore systems]\label{lem:moore}
For $\beta_1,\ldots,\beta_k\in F$, the matrix with entries $\beta_j^{p^l}$, $0\le l<k$, $1\le j\le k$, is invertible if and only if the $\beta_j$ are independent over $\F_p$. If $z=\sum_j c_j\beta_j$ with $c_j\in\F_p$, the coefficients are the solution of the system with right-hand side $(z^{p^l})_{0\le l<k}$.
\end{lemma}
\begin{proof}
A prime-field dependence gives a column dependence. Conversely a nonzero row dependence gives a nonzero polynomial $\sum_{l<k}a_l Y^{p^l}$ of degree at most $p^{k-1}$ vanishing on the $\beta_j$. It is $\F_p$-linear as a function, so it vanishes on their entire span. If they are independent this gives $p^k$ distinct roots, a contradiction. The formula for the solution follows from Frobenius fixing each $c_j$.
\end{proof}

Each server applies Lemma~\ref{lem:moore} to the actual packed query and recovers its mask. It sends the native dot product of that mask with $x$. Subtracting the first answer from the second gives $(1-2r_i)x_i$; multiplying by the same sign recovers $x_i$ in every characteristic. Thus the logical four widths in this mode are $2,2,1,1$, with zero error on every successful sample. There is no bound on the extension degree, and the dictionary need not span even a single record of the database. It is a dictionary for the query bits only.

\subsection{A capped Frobenius-span dictionary for low-degree samples}\label{sec:frobenius}
When the sample fails the degree test, the client uses fresh independent fair bits to generate the two queries of the Boolean protocol. The servers cannot assume that the ambient extension has bounded degree. We use a bounded dictionary algorithm that is correct on every database whose Frobenius span has dimension at most $R_f=2N$, and otherwise returns a prescribed dummy reply. This algorithm depends only on the database, not the target or query, so both servers choose the same header. We give the details to avoid assuming a field presentation, a factorization oracle, or a supplied extension basis.

Write $\sigma(y)=y^p$, and let
\[
 V=\operatorname{span}_{\F_p}\{\sigma^t x_j:1\le j\le N,\ t\ge0\},\qquad r_V=\dim_{\F_p} V.
\]
The minimal polynomial of the linear operator $\sigma|_V$ has degree exactly $r_V$. Cayley--Hamilton gives the upper bound. Conversely, a nonzero annihilator of degree $d'$ would yield a nonzero linearized polynomial of degree $p^{d'}$ with all $p^{r_V}$ elements of $V$ as roots, forcing $d'\ge r_V$.

For each record $x_j$ compute its monic annihilator $A_{x_j}(Z)$: take the first prime-field dependence among $x_j,\sigma x_j,\ldots,\sigma^{R_f}x_j$. Use Lemma~\ref{lem:moore} to test independent prefixes, and solve for the first dependence using the Moore matrix of the preceding independent vectors. Uniqueness ensures the coefficients are in the prime field. The zero record has annihilator $1$; an independent prefix of length $R_f+1$ certifies overflow. The least common multiple of these annihilators is the minimal polynomial on $V$, since annihilating a record also annihilates all of its iterates. Its degree is therefore $r_V$.

We require one native header from which the client can reconstruct a basis for $V$. Maintain a header $h$ whose annihilator $A$ is the least common multiple for the records processed so far; initially $h=0,A=1$. For the next record $x$ with annihilator $B$, set $L=\operatorname{lcm}(A,B)$, and declare overflow if $\deg L>R_f$. Otherwise define
\begin{equation}\label{eq:cyclicheader}
 S=\gcd(L,(L/A)^{R_f}),\qquad D=L/S,
 \qquad h'=(A/D)(\sigma)h+(B/S)(\sigma)x.
\end{equation}
Each irreducible factor of $L$ occurs in $S$ to its full multiplicity precisely when $B$ has higher multiplicity than $A$. Hence $S,D$ are coprime, $D\mid A$, and $S\mid B$. The two summands in $h'$ have annihilators $D$ and $S$: for example $Q(\sigma)(A/D)(\sigma)h=0$ if and only if $A$ divides $Q(A/D)$. The cyclic spaces of these summands intersect trivially because their annihilators are coprime. A polynomial kills their sum exactly when it kills both. Thus $h'$ has annihilator $L$. This inductive construction uses polynomial gcd and division over $\F_p$, not factorization. At the end $h,\sigma h,\ldots,\sigma^{r_V-1}h$ are independent and lie in $V$, so they form its basis. The client obtains $r_V$ and the same basis by applying the capped annihilator algorithm to the received header. If $r_V=0$ use the empty basis and header zero. The failure rule can also use the all-zero reply, interpreted as the empty basis; there is no need for an additional transmitted overflow flag. The server's overflow detection is equivalent to $r_V>R_f$.

\paragraph{Bit planes and packed answers.}
For $r_V\le R_f$ solve each record in the header basis by Lemma~\ref{lem:moore}. A coefficient in $\F_p$ is represented by its unique integer residue in $[0,p-1]$, recovered by equality tests against the $p$ native constants. Let $h_p=\lceil\log_2 p\rceil$ and $k_p=\lfloor\log_2 p\rfloor\ge1$. Write the coefficient in $h_p$ bits. There are $r_Vh_p$ binary database planes. Invoke the Boolean answer algorithm on each plane, always with the same local query. This is the ordinary reuse of a query across planes, but we do not transmit all the Boolean answers separately. For each of the $b_b$ answer slots and each of the $r_V$ basis coordinates, split the $h_p$ Boolean outputs (one per digit plane of that coordinate) into two chunks of at most $k_p$ bits. Two chunks suffice since $h_p\le2k_p$. Each chunk, viewed as an integer, is strictly less than $p$ and therefore encodes a prime-field element injectively. Combine the first chunks over the basis into a single native element, and likewise the second chunks. Send the header and these two elements per Boolean answer slot. An empty chunk gives zero; for $p=2$ only one is needed, but we retain both slots.

The receiver reconstructs the basis, applies Moore solves to recover both chunks of each slot, extracts the digits by prime-field equality, and runs the actual Boolean decoder with the retained query seed separately on each plane. It recombines the recovered coordinate digits and then the basis coefficients. Both servers use the same deterministic dictionary computation, so the planes agree. For each fixed database and target, a union bound over the $r_Vh_p$ invocations gives error at most $r_Vh_p\epsilon_b$ on this branch when the dictionary exists. Independence between these errors is not needed: we use the very same query and seed for every plane. In particular, a perfectly correct Boolean protocol gives recovery on every fair tape whenever $r_V\le R_f$. The four logical widths are $U_b,U_b,1+2b_b,1+2b_b$. The entire upload law is exactly the law of a single Boolean invocation, not a product of potentially leaking encodings of the database.

\paragraph{Bounded implementation.}
For fixed $p\le P$, all Frobenius powers above use repeated squaring with the known exponent $p$. The annihilator computations, gcds, least common multiples, and the update \eqref{eq:cyclicheader} use arrays of bounded polynomial degree in $R_f$, with bounded loops and pivot tests. For the exponentiation in the gcd one may reduce modulo $L$. Moore elimination uses nonzero pivots or guarded divisions. Overflow is detected without having to continue orbit enumeration. The prime-field residue lookup uses at most $P$ equality tests per coefficient. Pad the basis to the public cap, and execute loops with bit-valued activation flags; inactive or invalid pivots use guarded denominators. All this is a finite field-independent circuit for the bounded range of characteristics, with cost polynomial in $N,P,R_f$ and the size of the Boolean protocol. It does not depend on $[F:\F_p]$.

\subsection{Error and privacy of the mixture}\label{sec:sampleerror}
Write $F=\F_{p^e}$, where $e$ is used only in the analysis. If $r_V>2N$ then $e>2N$. Any element of prime-field degree $j<N$ is a root of $Y^{p^j}-Y$; hence the count of failing samples is at most $\sum_{j=1}^{N-1}p^j$. In particular, if $e>2N$,
\begin{equation}\label{eq:sampleerr}
 \Pr(\deg g<N)\le p^{-e}\sum_{j=1}^{N-1}p^j
 < \frac{p^{N-e}}{p-1}\le2^{-N}.
\end{equation}
On a successful sample the dot-product mode is always correct, even if the span cap fails. On a failed sample with bounded span, only a Boolean decoding error can occur. Thus the small-characteristic compiler has pointwise error at most
\begin{equation}\label{eq:genericerr}
 2N\lceil\log_2 P\rceil\epsilon_b+2^{-N}.
\end{equation}
For $P=N$ and a zero-error Boolean protocol the only possible errors are the simultaneous occurrence of a low-degree sample and span overflow. The bound is uniform over all fields and all native databases, without conditioning on a favorable target. In particular all prime fields and all extensions of degree at most $2N$ are perfectly correct on every seed.

The mode flag is a function of the field and the independent sample, not of the target. Conditional on each successful sample the query pair at either site has a target-independent marginal; conditional on a failing sample the Boolean protocol is run with fresh coins, so its complete single-site marginal TV distance is at most $\eta_b$. Zero padding and deterministic tagging do not increase this distance. By convexity of total variation, the mixture has distance at most $\eta_b$ (zero for perfect Boolean privacy). This argument includes the native sample itself whenever it is transmitted, all flags, role tags, and all coordinates of the complete query.

\section{Combining the characteristic ranges}\label{sec:assemble}
BPP establish the required communication scale for perfectly correct and perfectly private Boolean PIR \cite[Theorem~22 and Section~6]{bpp}. For the small-characteristic compiler we give a direct fixed-fair-tape implementation from Section~\ref{sec:large-recursion}, avoiding a separate exact-sampling issue in an auxiliary prime field. The generator selects a public prime $q_*>N$ with $q_*<2N$ for $N\ge2$ by deterministic search and primality testing (Bertrand's postulate). Run the large-characteristic protocol over this \emph{fixed auxiliary} field on a bit database. All query randomness is a fixed fair tape; its query and decoder control bits and its auxiliary prime-field calculations have polynomial-size Boolean circuits, uniformly obtained by ordinary binary arithmetic and modular inversion on $O(\log N)$-bit residues. Encode each auxiliary-field answer as $\lceil\log_2 q_*\rceil$ bits; decode the output bit exactly. Query privacy is unchanged, and the width overhead on the downloads is only $O(\log N)$. This gives $\epsilon_b=\eta_b=0$ and $\log U_b,\log b_b=O(a^2)$, with a polynomial-time uniform Boolean circuit family. These Boolean computations are simulated on bit wires in the actual native field, not by interpreting the auxiliary rational constants in that field. Small $N$ use the direct bit protocol. This is merely a specialization and Boolean simulation of the already proved large-characteristic construction.

To choose a branch, all parties check the native integer constants for primes $p\le N$ by zero checks. At most one is zero, and it identifies the characteristic. Otherwise use the large-characteristic branch. The client has one native uniform sample and enough independent fair bits for the alternatives, ignoring unused inputs. The client sends a mode bit for the high-degree packed-query case in small characteristic. The large-characteristic case and the characteristic itself are determined locally and need no tag. Both uploads can have width $U$ and both downloads width $W$, where
\begin{equation}\label{eq:mainwidth}
 U=1+\max\{2,U_b,U_r\},\qquad W=\max\{1,1+2b_b,V_r\}.
\end{equation}
Here $U_b,U_r$ already include any role tags required by their answer circuits. In the packed-query case the two servers perform exactly the same dot-product computation, so no role tag is needed within the two slots. The added mode bit in $U$ is enough to select that case; remaining slots are padded by zero. The same ANS circuit computes the selected deterministic answer at both sites. All four widths are fixed before the field, database, target, or random sample is chosen.

\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Logical mode & Each upload (before outer tag) & Each download \\
\midrule
$p>N$ & $U_r$ & $V_r$\\
$p\le N$, high-degree sample & $2$ & $1$\\
$p\le N$, low-degree sample & $U_b$ & $1+2b_b$\\
\midrule
Physical interface & $U$ & $W$\\
\bottomrule
\end{tabular}
\end{center}

In an arithmetic circuit, branch selection can be implemented by computing bounded alternatives and multiplying by Boolean selection flags. In particular every division must be defined even on an inactive branch. Use $y+[y=0]$ as the denominator when an intended nonzero denominator is possibly zero on an inactive branch; if an inverse is meant to be zero at zero, use $(1-[y=0])/(y+[y=0])$. These formulas apply in characteristic two as well. Equality flags and bounded control are implemented by zero checks and ordinary bit arithmetic; the valid chosen branch is not changed by the guards. Generating all the primes, Frobenius schedules, eliminations, and alternative circuits for $p\le N$ costs polynomial time, and multiplying the polynomial work per characteristic by their number still gives polynomial size and generation time. No loop has a bound depending on the native field size or its extension degree. Rational constants in the large-characteristic branch are formed from $0,1$ and guarded division, while the auxiliary Boolean simulation uses bit arithmetic alone. For any fixed field, each mode is perfectly private by the respective complete-query argument. The choice between large and small characteristic is field-only, and the remaining choice is independent of the target. Equation~\eqref{eq:sampleerr} supplies the uniform $2^{-N}$ error bound, with zero error in the large-characteristic branch. Finally, \eqref{eq:rwidth} and \eqref{eq:mainwidth} give $C(N)=2U+2W=2^{O(a^2)}$. This proves Theorem~\ref{thm:quadratic}.

\section{Boolean and all-field arithmetic PIR at unrestricted circuit size}\label{sec:bridge}
The preceding compiler has an additional consequence if the cost of arithmetic computation is not restricted. We keep the one-round replicated-server interface, the common arithmetic answer circuit, independent native samples and fair bits, and black-box field operations of the arithmetic model, but at each $N$ allow arbitrary finite circuit descriptions, not necessarily of polynomial size. For a computable family of input Boolean circuits the construction below is also computable uniformly, with no polynomial-time requirement. A Boolean protocol means a one-round two-server protocol with a finite fair tape and deterministic replies and decoding; arbitrary finite bit functions admit circuit representations by their truth tables. Padding and a fixed role tag may be used to make the widths equal at constant-factor cost.

\begin{theorem}[Communication equivalence]\label{thm:bridge}
Let a Boolean PIR for $N$ bits have fixed padded bit widths $u,u,b_b,b_b$, pointwise error $\epsilon_B$, and single-server pairwise query TV distance at most $\eta_B$. For each integer $1\le L\le N$ there is a single all-field arithmetic protocol with widths
\begin{equation}\label{eq:bridgewidth}
 U'=1+\max\{2,\lceil N/L\rceil,u\},\qquad
 W'=\max\{1,1+2b_b\},
\end{equation}
for each upload and download respectively, pointwise error at most $2NL\epsilon_B+2^{-N}$, and single-server pairwise TV distance at most $\eta_B$. The Boolean protocol need not have linear answers or linear reconstruction. Conversely, restricting an all-field protocol in this unrestricted-size variant to $\F_2$ gives a Boolean PIR with the same four widths, error and privacy bounds. Consequently for negligible error and statistical privacy the two models have equivalent communication up to constant factors (and an additive constant).
\end{theorem}
\begin{proof}
Fix $L$, set $P=2^L$ and $h=\lceil N/L\rceil$, and enumerate all primes up to $P$ as public constants. Testing those constants identifies the characteristic when $p\le P$ and otherwise detects $p>P$. This is a finite arithmetic computation, although it may be very large.

If $p>P$, take an independent uniform $N$-bit mask $r$ and its flip $r'=r\oplus e_i$. Partition the masks into $h$ successive blocks of at most $L$ bits. Encode a block as its ordinary radix-two integer in the prime field. Since $p>2^L$, all its possible integers are distinct in $F$, including in extensions. Each server receives its packed mask and recovers its bits by testing equality with the public constants $0,\ldots,2^L-1$ (using the appropriate length for the final block). The two logical answers are native dot products of the recovered masks with the database. Signed subtraction recovers the requested symbol exactly. Each server's complete mask law is uniform before packing because the flip is a bijection, and deterministic packing preserves privacy. The logical widths are $h,h,1,1$.

If $p\le P$, use the small-characteristic compiler of Section~\ref{sec:small} with the supplied Boolean protocol, including all of the constructions in its proof. On a high-degree uniform native sample the query is packed into two native elements via the independent powers of that sample; the Moore solve recovers the mask, and a signed dot-product difference recovers the entry. On a low-degree sample the capped Frobenius dictionary either detects overflow and returns a dummy answer, or constructs a common basis of at most $2N$ coordinates. For a bounded span, each prime-field coordinate has at most $L$ bits, and the same Boolean query is used on each of at most $2NL$ fixed bit planes. Each Boolean answer slot is packed into two native elements in that basis, with a single header per server. The receiver unpacks and runs the original Boolean decoder separately on every plane. The chance any plane is incorrect is at most $2NL\epsilon_B$ by the union bound. When the dictionary overflows, $e>2N$, and the probability of the low-degree mode is at most $2^{-N}$ by \eqref{eq:sampleerr}. Conditional on each independent native sample the marginal law either is exactly private or is the marginal of the given Boolean query; mixing and padding preserve the upper bound $\eta_B$. Thus no statistical loss arises from packing.

Use one mode bit to distinguish the high-degree from low-degree case in small characteristic, and let the field tests select the large-characteristic case. The latter needs no additional tag within its packed-mask slots, while $u$ includes any role tag of the supplied Boolean protocol. Padding, safe division, and common-circuit selection as in Section~\ref{sec:assemble} give precisely \eqref{eq:bridgewidth}. All loops are bounded in terms of $N$ and $P$, even on failure. This completes the forward construction. In particular no representation of a native value is read; the large-characteristic integer packing and the small-characteristic coordinate extraction are realized by field operations and zero checks. The proof of this compiler does not assume the supplied bit functions satisfy any algebraic identity on native data.

For the converse take $F=\F_2$. A native symbol is now a bit, and both random gates are independent fair-bit gates. Every field operation and zero check has a Boolean implementation; any division convention can be fixed consistently with the original protocol's allowed field implementation. Its Boolean simulation is therefore one round, has the original four widths, and inherits its pointwise error and complete-query privacy.

To obtain the constant-factor assertion, write $C_B=2u+2b_b$ and set
\[
 H=\min\{N,\max(1,\lceil C_B\rceil)\},\qquad L=\lceil N/H\rceil.
\]
Then $h\le H$ and $2U'+2W'=O(C_B+1)$. The error term is at most $2N^2\epsilon_B+2^{-N}$, negligible whenever $\epsilon_B$ is negligible, while privacy does not deteriorate. This and the reverse simulation prove the stated equivalence of communication scales.
\end{proof}

\paragraph{Computational cost.}
If the input Boolean family is polynomial-time uniform, the forward construction is generable and evaluable in $2^{O(L)}\operatorname{poly}(N)$ time: enumeration and equality lookup cost polynomial in $2^L$, and the bounded dictionary routines are polynomial in $P=2^L$ and $N$. The loops over bit planes and over the characteristics have the same bound. If $C_B=O(\log N)$, choosing $H=\min(N,\lceil\log_2(N+1)\rceil)$ gives logarithmic all-field communication and time $2^{O(N/\log N)}\operatorname{poly}(N)$. This is not a polynomial-time uniform arithmetic PIR construction. Choosing $L=O(\log N)$ instead makes this particular simulator polynomial time but leaves an explicit $\Omega(N/\log N)$ mask-width term. This tradeoff is an upper bound for this simulator, not a lower bound for all compilers. The equivalence statement does not assert a zero-error forward reduction.

\paragraph{Relation to earlier transformations.}
Chor, Goldreich, Kushilevitz, and Sudan \cite[Proposition~4 in the conference version; Proposition~4.1.1 in the journal version]{cgks} reuse one PIR query on the successive bits of a record. That transformation keeps the upload and multiplies the download by the bit length. Here we use query reuse too, but the record coordinates must be computed with black-box field operations and the answer bits are packed into native elements; the number of communicated elements does not grow with the coordinate count. Maurer and Raub \cite[Lemma~4 and Section~3]{maurer-raub} study representation and coordinate recovery in black-box extension fields using a basis or generators and prime-field representation. Our capped Frobenius-span construction provides its own dictionary from the database and covers unbounded ambient degrees by the separate native-query mode. AIS \cite[Theorem~5.3]{ais} characterize arithmetic PIR in terms of linear reconstruction with short arithmetic descriptions of matrices over sufficiently large fields, under their degree restrictions and corresponding extensions; that is not an equivalence to arbitrary Boolean PIR. AIS \cite[footnote~7]{ais} also discuss bitwise retrieval of an explicitly represented field element in the weaker arithmetic model, with a download factor proportional to the representation length. Here the field remains opaque and we count native elements with no representation-length factor. Theorem~\ref{thm:bridge} separates this communication question from efficient arithmetic computation.

\section{The strictly arithmetic zero-error construction: overview}\label{sec:strict-overview}
We now prove Theorem~\ref{thm:main}, independently of the large- and small-characteristic algorithms above. In this part all randomness consists of a fixed fair-bit tape. All four messages are charged, the same deterministic generator produces the circuits for every field, and with the fair bits supplied as inputs the circuits use only $0,1,+,-,\times$. We use the same common-answer, equal-width interface of \cite[Definition~2.3]{ais}. Public parameters, including all integer tables, are part of the circuit descriptions, not extra messages or correlated randomness. Notation in the following construction is local to this proof.

\paragraph{The difficulty with arithmetic reconstruction.}
For the strictly arithmetic construction, binary PIR can make use of operations that are special to the database characteristic. Here, we separate the bit-valued control information from the field-valued database. The client sends a randomly shifted binary address and integer-masked functions of that address to the first server; the second server gets the random seed. On each database unit vector, we construct an integer identity whose value is a fixed multiple of the equality predicate. Only after assembling the identity do we specialize its coefficients to $F$. Thus it is harmless to use roots of unity in an auxiliary integer ring, even if they have no suitable interpretation as individual elements of $F$. It is not harmless, however, to leave a division by two or three in the reconstruction. We use two independent branches, with pure powers of two and three as their respective scales. 

\paragraph{From large to short probes.}
The construction is a recursion on the Fourier support of the address. Each layer extracts a quantity that the first server can evaluate from its received query and leaves a residual whose coefficients depend only on the hidden seed. A naive extraction can make the residual's hidden words too long, or require too many new masks. We first use a cyclotomic construction whose dictionary has logarithmic size $O(a^2)$ per layer. Integer isolation tests keep its word length under control. After $O(\log a)$ layers the support is sufficiently small for a more expensive local evaluation algorithm. The later layers use a different kind of probe: a short code in each small group, together with an integer table for the number of missing ones in a hidden word. The table removes every error frequency of low group weight, even though its values need not be accurate pointwise. This reduces the logarithmic dictionary cost to $O(a\log a)$ per layer, for $O(a)$ layers. The same support reduction also makes a short terminal reply possible.

Section~\ref{sec:masks} explains the masks and their exact integer lifts. Section~\ref{sec:isolation} develops the common row tests, and Sections~\ref{sec:early}--\ref{sec:late} give the two support-reduction operations. Section~\ref{sec:recursion} assembles their integer identities; Sections~\ref{sec:parameters} and \ref{sec:communication} account for parameters and communication. Appendix~\ref{app:generator} supplies the uniform generator, including the ordered-word evaluation used in both stages.

\section{Integer masks, cut points and the initial Fourier expansion}\label{sec:masks}
All logarithms are base two unless indicated otherwise. Write $[P]$ for the integer indicator of a predicate $P$. Pad the database with zeros to length $2^n$, indexed by binary strings $z$. It suffices to construct the recovery identity on every unit database $e_z$, then extend it linearly in the native database entries. We describe one branch, indexed by $\ell\in\{2,3\}$. The branches use independent random bits.

Let $K_\ell$ be a power of $\ell$, to be fixed in Section~\ref{sec:parameters}, let $\zeta$ be a primitive $K_\ell$-th root of unity, and put
\[
 O'=\Z[\zeta],\qquad \omega=\zeta^{K_\ell/\ell},\qquad
 D_0=\varphi(K_\ell),\qquad \chi_t(u)=\omega^{t\cdot u}.
\]
The ring $O'$ has the power basis $1,\zeta,\ldots,\zeta^{D_0-1}$; $\pi$ denotes the constant-coordinate projection. The character index and its argument lie in $\F_\ell^n$. This is an auxiliary group, not the database field. Actual addresses are binary in both branches. Fourier expansions are taken in the fraction field of $O'$ (indeed, their denominators are powers of $\ell$), and all such denominators will be cleared.

Initially the client samples $n$ independent bits $\alpha$ and sets $u=i\oplus\alpha$, where $\oplus$ is bitwise XOR. The first server receives $u$ and the second receives $\alpha$ as part of its seed. For any binary $z$ the coefficient of $\chi_t$ in the function $[u=z\oplus\alpha]$, extended to all $u\in\F_\ell^n$, is
\begin{equation}\label{eq:initial}
 C^0_{t,z}(X)=\ell^{-n}\prod_{h=1}^n
 \left((1-X_h)\omega^{-t_h z_h}+X_h\omega^{-t_h(1-z_h)}\right).
\end{equation}
At $X=\alpha$, Fourier inversion gives the stated equality predicate. The formal bits in this expression are hidden from the first server. Subsequent layers will replace the dependence on these bits by dependence on longer lists of hidden bits, while shortening the frequency support.

\subsection{Why mask in an integer residue space?}
Every probe used below takes values in an auxiliary integer ring with coordinates in $\{-1,0,1\}$. For a hidden bit $x_\gamma$ and a probe coordinate $f(u)$, send
\begin{equation}\label{eq:mask}
 y=(\beta+x_\gamma f(u))\bmod M,\qquad M=2^w,
\end{equation}
where $\beta$ is uniform in $\{0,\ldots,M-1\}$. Both $\beta$ and $y$ are represented by $w$ bits. One could mask directly in the database field, but then the integer quantities needed later, in particular the deficit of a word, would be lost in small characteristic. Masking in a finite integer residue space avoids that problem, and uniform residues use exactly $w$ independent fair bits. The remaining issue is how to lift a residue sum to an exact integer sum without sending the mask.

\begin{lemma}[A common cut point for a layer]\label{lem:cut}
Suppose the layer has $p$ scalar mask coordinates and $M>2p$. There is a cut point $c\in\{0,\ldots,2p\}$, determined by the original masks alone, such that for every mask in the layer and every $\epsilon\in\{-1,0,1\}$,
\begin{equation}\label{eq:lift}
 L_c((\beta+\epsilon)\bmod M)=L_c(\beta)+\epsilon,
 \qquad L_c(v)=v+M[v<c].
\end{equation}
\end{lemma}
\begin{proof}
Choose the first candidate distinct from every $\beta$ and every $(\beta+1)\bmod M$. At most $2p$ candidates are forbidden. The map $L_c$ gives the representative of a residue in the interval $[c,c+M-1]$. Neither a step of $-1$ nor a step of $+1$ from $L_c(\beta)$ crosses an endpoint, by the choice of $c$. This proves the identity.
\end{proof}

The client and the second server can compute the honest cut $c_j$ of layer $j$ from its raw masks. The first server cannot; instead, it gives one public contribution for every candidate cut in that layer. The client will select the honest one. This does not multiply the number of candidates across layers. To see why, introduce a new formal bit $X_{\sigma}$ for each scalar mask, with honest value $\sigma=[\beta<c_j]$. In the next layer we keep all old labels, all new mask bits, and these new flag labels. The formal integer lift of a mask is the linear form
\begin{equation}\label{eq:formal-lift}
 \mathcal L_\beta(X)=\sum_{h=0}^{w-1}2^h X_{\beta[h]}+M X_\sigma.
\end{equation}
Its value on the honest labels is $L_{c_j}(\beta)$. We do not expand the comparison that defines $\sigma$ into the residual polynomial. The flag is a named bit with a prescribed honest value, just like the original address-mask bits. The flag itself is not uploaded. All subsequent probe translations may depend on these labels, which are already determined before the corresponding fresh masks are sampled.

\subsection{Words and layers}\label{sec:words}
Let $\Gamma_j$ be the publicly fixed set of genuine bit labels available at the start of layer $j$, with $\Gamma_0=[n]$. Add a padding letter $\star$, with constant value one. A word $W=(\gamma_1,\ldots,\gamma_{H_j})$ represents
\[
 \wordval{W}(X)=\prod_{p=1}^{H_j} X_{\gamma_p},\qquad X_\star=1.
\]
We retain an ordered representation: a coefficient is a formal $O'$-linear combination of words of length $H_j$, even though honest scalar evaluation uses commutative multiplication. Repeated occurrences of a letter are allowed. A formal linear form is represented as a linear combination of letters, with constants represented by $\star$. Initially take $H_0=n(a+2)$; expand $\ell^n C^0_{t,z}$ position by position in \eqref{eq:initial}, padding with $\star$. This representation is not explicitly listed by the eventual generator.

\section{Codes and integer row tests}\label{sec:isolation}
We need two ingredients in both stages: a code that turns a nonzero local Fourier mode into a loss of physical support, and a family of row tests that forces errors to occur in many disjoint blocks.

\begin{lemma}[A support-cancelling code]\label{lem:code}
For $k\ge1$ and $\ell\in\{2,3\}$, set $s=32(\ell-1)k$. A full-row-rank matrix $H\in\F_\ell^{k\times s}$ can be constructed in $\ell^{O(s)}$ time such that every nonzero row-space word has at least $s/8$ coordinates equal to $-1$.
\end{lemma}
\begin{proof}
Greedily construct a dimension-$k$ linear code of length $32k$ with minimum distance at least $8k$. At each extension, exclude the Hamming balls of radius $8k$ around the current span; the total excluded size is at most $\ell^k\sum_{j\le 8k}\binom{32k}{j}(\ell-1)^j<\ell^{32k}$. The inequality follows, for example, from the binary entropy bound at relative radius $1/4$ (for both $\ell=2$ and $3$). Searching all candidate vectors and checking their distance from the span takes $\ell^{O(k)}$ time. Replace every column of a generator matrix by its $\ell-1$ nonzero scalar multiples. Each nonzero coordinate in the original word now gives one coordinate equal to $-1$. There are at least $8k\ge s/8$ such coordinates, as required.
\end{proof}
For a block $B$ of $s$ active coordinates of a frequency $t$, define the map
\begin{equation}\label{eq:local-code}
 g_B(\xi)=H\operatorname{diag}(t_B)\xi_B\in\F_\ell^k.
\end{equation}
It is surjective because $t_B$ is entrywise nonzero. A nonzero character of $g_B$ pulls back to a frequency $\lambda H\operatorname{diag}(t_B)$ for $\lambda\ne0$. Multiplying by $\chi_{t_B}$ adds this frequency to $t_B$. At every position at which $\lambda H$ equals $-1$, the new coordinate vanishes. No new coordinate outside $B$ is created.

\begin{lemma}[Isolation tests]\label{lem:isolation}
For $m\ge 8$, write $b_m=\lceil\log_2(2m)\rceil$ and $q=mb_m$. There are $m$ rows of subsets $S_{b,e}\subseteq[q]$, $1\le b\le m$, $1\le e\le L$, with $L\le4096b_m$, such that for every nonempty $D\subseteq[q]$ at least half the rows contain a set meeting $D$ in exactly one element. The subsets can be generated deterministically in $2^{O(q+m)}\operatorname{poly}(q,m)$ bit time.
\end{lemma}
\begin{proof}
Partition possible sizes of $D$ into dyadic ranges $d_0\le |D|<2d_0$, where $d_0$ is a power of two not exceeding $q$. For each range and each row, choose independently
\[
 L_{d_0}=128\left(1+\left\lceil\frac{d_0}{m}
        \left\lceil\log_2(4q/d_0)\right\rceil\right\rceil\right)
\]
random subsets, including each coordinate with probability $1/(2d_0)$. A set isolates a fixed $D$ in this range with probability at least $1/8$. For a specified collection of $\lceil m/2\rceil$ rows, the probability of no isolating set in those rows is at most $2^{-\lceil m/2\rceil L_{d_0}/8}$. There are at most $2^m$ collections of rows and at most $2^{4d_0\lceil\log_2(4q/d_0)\rceil}$ sets in the size range. Substituting $L_{d_0}$ makes the sum of these bad-event probabilities, over all ranges, less than one: the summand is bounded by $2^{-7m-4d_0\lceil\log_2(4q/d_0)\rceil}$. Also, $\sum_{d_0}d_0\lceil\log_2(4q/d_0)\rceil\le 10q$. Since $q=m b_m$, the sum of the $L_{d_0}$ is at most $4096 b_m$ (using at most $2b_m$ ranges).

For determinism, fix the incidence bits one at a time by conditional expectation of the number of bad events. For a specified $D$, row collection and partially fixed incidence matrix, the bad-event probability is a product of failure probabilities of individual tests. Each such probability is computed from the number of already selected and still undecided coordinates of $D$. These are rational numbers of polynomial bit length, and the number of events to enumerate is at most $2^{q+m}$ times the number of ranges. Each next incidence bit can be chosen not to increase the expectation. Once all bits are fixed, the number of bad events is an integer less than one, hence zero.
\end{proof}

To test whether a word is all ones, partition it into $q$ consecutive, nearly equal groups. Denote the product in group $h$ by $g_h$; group length is at most $\lceil H_j/q\rceil$. With the isolation tests, set
\begin{equation}\label{eq:row}
 F_b(g)=\prod_{e=1}^L\left(1-|S_{b,e}|+\sum_{h\in S_{b,e}}g_h\right).
\end{equation}
If every $g_h$ is one then every row equals one. Otherwise at least half the rows vanish, since a test that hits exactly one zero group has value zero. The other rows need not be Boolean. Let $t_*=\lceil3m/4\rceil$ and define the integer multilinear threshold polynomial
\begin{equation}\label{eq:threshold}
 \mathcal J_m(Y)=\sum_{|I|\ge t_*}\prod_{b\in I}Y_b\prod_{b\notin I}(1-Y_b).
\end{equation}
\begin{lemma}[Errors in many rows]\label{lem:threshold}
For $g\in\{0,1\}^q$, put $v_b=F_b(g)$. Then $\mathcal J_m(v)=\prod_h g_h$, and every monomial of $\mathcal J_m(v+E)-\prod_h g_h$ in the formal errors $E_b$ uses at least $m/4$ distinct rows.
\end{lemma}
\begin{proof}
If $v$ is all ones, expand $1-\mathcal J_m$ using the complementary summation in \eqref{eq:threshold}; each term contains at least $m-t_*+1\ge m/4$ factors $1-Y_b$. If $g$ is not all ones, at most $\lfloor m/2\rfloor$ entries of $v$ are nonzero. In every term of \eqref{eq:threshold}, at least $t_*-\lfloor m/2\rfloor\ge m/4$ of the factors $Y_b$ have $v_b=0$ and must be supplied by distinct errors. This proves both the value and the error claim, regardless of the nonzero row values.
\end{proof}
For later expansion, write $\mathcal J_m(Y)=\sum_{I\subseteq[m]}a_I\prod_{b\in I}Y_b$, where $a_I=0$ for $|I|<t_*$ and
\[
 a_I=(-1)^{|I|-t_*}\binom{|I|-1}{t_*-1}\quad (|I|\ge t_*).
\]
This follows by expanding the factors $1-Y_b$ and the alternating binomial sum. We use this monomial expansion to define an ordered-word representation; the error argument uses \eqref{eq:threshold} instead.

\section{The initial support-reduction stage}\label{sec:early}
The first stage uses large cyclotomic probes. Set $k_0=\log_\ell K_\ell$, $s_0=32(\ell-1)k_0$ and use Lemma~\ref{lem:code} with $k=k_0$. For every $s_0$-subset $B\subseteq[n]$ (in increasing order) and every nonzero frequency pattern $t_B\in(\F_\ell^*)^{s_0}$, the dictionary contains the probe
\begin{equation}\label{eq:theta}
 \theta_B(\xi)=\zeta^{\ind(g_B(\xi))},
\end{equation}
where $\ind$ interprets the $k_0$ entries as base-$\ell$ digits. Its power-basis coordinates belong to $\{-1,0,1\}$, by reduction using $\Phi_{K_\ell}(Z)=\sum_{v=0}^{\ell-1}Z^{vK_\ell/\ell}$. Each layer of the first stage allocates an independent scalar mask for every coordinate of this probe and every $\gamma\in\Gamma_j$. As in \eqref{eq:mask}, the first server receives the masked coordinates $y_{B,\gamma,v}$, while the seed contains the raw masks. Here and below a dictionary entry includes the frequency pattern, suppressed from the probe notation.

Fix a parent frequency $t$ of support size $r\ge8s_0$. Partition its support, in increasing order, into $m=\lfloor r/s_0\rfloor$ full blocks and a remainder. Call the full blocks $B_1,\ldots,B_m$. Use the tests of Lemma~\ref{lem:isolation}, and split a parent word $W$ of length $H_j$ into $q=mb_m$ groups. The first server, at a candidate $c$, can replace each genuine letter in a group by
\begin{equation}\label{eq:earlypub}
 D^{c}_{b,\gamma}(u,y)=\theta_{B_b}(u)^{-1}
                 \sum_{v=0}^{D_0-1}\zeta^v L_c(y_{B_b,\gamma,v}).
\end{equation}
For the formal residual use, instead,
\begin{equation}\label{eq:earlyformal}
 \widetilde D_{b,\gamma}(\xi,X)=X_\gamma+\theta_{B_b}(\xi)^{-1}
                   \sum_{v=0}^{D_0-1}\zeta^v\mathcal L_{\beta_{B_b,\gamma,v}}(X).
\end{equation}
Both replacements equal one for $\star$. At $\xi=u$ and the honest seed, \eqref{eq:earlypub} with $c=c_j$ agrees with \eqref{eq:earlyformal}, by Lemma~\ref{lem:cut}. For each block $b$ let $Y_{b,h}$ be the product of replacements in group $h$. We use $F_b(Y_{b,*})$ as its row value, and combine rows by $\mathcal J_m$. Denote this unmodulated public estimate by $G^c_{W,t}(u,y)$ and its formal counterpart by $\widetilde G_{W,t}(\xi,X)$.

Fix all hidden labels at their honest values. The ideal row value is $F_b(g)$, for the true group products $g_h$. Every term in its error has the form $c_{b,h}\theta_{B_b}(\xi)^{-h}$, with $1\le h\le L\lceil H_j/q\rceil$ and $c_{b,h}$ independent of $\xi$. Provided this upper bound is less than $K_\ell$, every such negative power of $\theta_{B_b}$ has zero mean: $g_{B_b}$ is surjective, and the geometric sum of the $K_\ell$-th roots of unity vanishes. Its Fourier support lies in the row space of $H\operatorname{diag}(t_{B_b})$ by invariance under the kernel of $g_{B_b}$. The zero mode is absent. Lemma~\ref{lem:code} therefore shows that multiplying any error mode by the original block character removes at least $s_0/8$ coordinates.

Lemma~\ref{lem:threshold} forces every error term after combining rows to involve at least $m/4$ distinct blocks. Because the blocks are disjoint, the losses add. Consequently the residual
\[
 \chi_t(\xi)\big(\wordval{W}(X)-\widetilde G_{W,t}(\xi,X)\big)
\]
on honest labels has Fourier support only at indices $\eta$ satisfying
\begin{equation}\label{eq:earlydrop}
 \supp\eta\subseteq\supp t,\qquad
 |\supp\eta|\le r-ms_0/32\le(63/64)r.
\end{equation}
We used $m\ge r/(2s_0)$. Frequencies of weight below $8s_0$ are not processed in this stage; they are passed through. At a later step the same argument is applied to the new support, not the original one.

For the formal representation, expand each monomial of $\mathcal J_m$ by selecting either a constant or one permitted group from each factor of \eqref{eq:row}. Substitute the linear forms \eqref{eq:earlyformal} in the selected groups. Order the emitted letters by old position, and within each position by the selected factor (or \emph{slot}) in a fixed order. There are at most $mL\lceil H_j/q\rceil\le8192H_j$ emitted letters, provided $H_j\ge q$. Padding to $H_{j+1}=2^{16}H_j$ accommodates this expansion, the signal word itself, and pass-through words. The frequency truncation \eqref{eq:earlydrop} is part of the definition of the next formal coefficient. It need not be an identity for arbitrary non-Boolean substitutions of the labels; it is valid at every honest seed.

\section{Integer tables for a hidden product}\label{sec:table}
The previous operation requires a cyclotomic root whose order exceeds the hidden degree. This is why its physical block width is $\Theta(a)$: even the initial word has length of order $n$. If the same kind of block were used for all $\Theta(a)$ layers, the dictionary alone would cost $\Theta(a^3)$ in the logarithm of the communication.

For the later stage we want the physical probes to be much shorter. Instead of representing a hidden product by a polynomial in a large root of unity, we represent it by an integer deficit. For a subword $W'$ of hidden bits, ignoring padding letters, let
\[
 h=\sum_{\gamma\text{ occurring in }W'}(1-x_\gamma).
\]
Repeated letters are counted with multiplicity. The product of the subword is exactly $[h=0]$. We seek a table that can recognize this equality in the presence of integer noise. We do not require it to do so pointwise. Rather, its constant Fourier coefficient must be correct and its error must have no low group-weight modes.

\begin{lemma}[A deficit table]\label{lem:table}
Fix $\ell\in\{2,3\}$, let $\omega$ be a primitive $\ell$-th root of unity, and put $O_\ell=\Z[\omega]$ with basis $1$ for $\ell=2$ and $1,\omega$ for $\ell=3$. Write $f=\ell-1$ and let $v(j)\in\Z^f$ be the coordinate vector of $\omega^j$. For sufficiently large $b$, set $H_*=2^b$. There exist $k=\Theta(b)$ logical positions in $J=\Theta(b/\log b)$ equally sized groups, and $d=\Theta(J)$, with the following property. Set $G=\F_\ell^k$, let $v(g)$ concatenate the $v(g_i)$, and let $\gw(\eta)$ count the groups in which $\eta$ is nonzero. For any integer $B_{\max}\ge0$ there are a pure $\ell$-power $\Delta$ and finite tables $P_g:\Z^{kf}\to O_\ell$ such that
\begin{equation}\label{eq:table}
 \sum_{g\in G}\omega^{-\eta\cdot g}P_g(B+h v(g))
 =\ell^k\Delta[\eta=0][h=0]
\end{equation}
for all $0\le h\le H_*$, all $B\in[-B_{\max},B_{\max}]^{kf}\cap\Z^{kf}$, and all $\eta$ with $\gw(\eta)<d$. The tables may be set to zero outside the enlarged output box. Their size, generation bit time, and the bit lengths of their integer coordinates and $\Delta$ are bounded by $2^{O(k(1+\log(B_{\max}+H_*+2)))}$.
\end{lemma}
\begin{proof}
\emph{Laurent rank.} For variables $T=(T_{i,c})_{i\in[k],c\in[f]}$, write $T^u$ for the Laurent monomial with exponent vector $u$. Consider the matrix
\begin{equation}\label{eq:laurent}
 \mathcal M_{g,(h,\eta)}=\omega^{-\eta\cdot g} T^{h v(g)},
\end{equation}
with $g\in G$, $0\le h\le H_*$ and $\gw(\eta)<d$. We prove that it has full column rank over the rational function field of any algebraically closed coefficient field of characteristic zero or of characteristic different from $\ell$, for each primitive image of $\omega$.

Take
\[
 J=32\left\lceil\frac{b}{\lfloor\log b\rfloor}\right\rceil,
 \qquad e=\lceil\log_\ell(2048b+1)\rceil,
 \qquad k=Je,\qquad d=\lfloor J/16\rfloor.
\]
Choose $J$ distinct auxiliary primes $p_j\in[1024b,2048b]$. There are enough for large $b$ by the prime number theorem, and they can be found by trial division. Divide the logical positions into $J$ groups of size $e$. In any one of the coefficient fields under consideration, at most one prime equals the characteristic. Call its group bad if it exists. Set all variables in that group to one. In each good group $j$ choose a primitive $p_j$-th root $\xi_j$. For the position numbered $i=0,\ldots,e-1$ within this group, set $c=\ell^i$. Specialize the one binary variable to $\xi_j^{-c/2}$ (the exponent is interpreted modulo $p_j$). For the ternary branch, specialize the two variables to $(\xi_j^{-c},1)$. Indeed, the ternary exponent vectors of $1,\omega,\omega^2$ are $(1,0),(0,1),(-1,-1)$, and the specialized monomials are $\xi_j^{-c},1,\xi_j^c$. In both branches the resulting value at symbol $g_i$ is a fixed nonzero scalar times $\xi_j^{c g_i}$.

Ignoring a nonzero scalar depending on $h$, the unmodulated vector within good group $j$ is therefore
\[
 (\xi_j^{h t})_{0\le t<\ell^e},\qquad t=\sum_{i=0}^{e-1}\ell^i g_i.
\]
There are $p_j$ distinct residue classes of $h$ modulo $p_j$. The corresponding vectors are linearly independent by the Vandermonde determinant on their first $p_j$ coordinates, since $\ell^e\ge p_j$. Choose an invertible linear change of basis in the group sending each residue vector to its own standard basis vector.

The full column of \eqref{eq:laurent} is a tensor product of group vectors. For $\gw(\eta)<d$, at most $d-1$ groups have their vectors modified by characters, so all other good groups are still pinned to the coordinate for $h\bmod p_j$. For $h\ne h'$, the product of the primes at which their residues agree divides the nonzero integer $|h-h'|\le 2^b$. Their residue strings thus differ on at least
\[
 J-1-\frac{b}{\log(1024b)}>2(d-1)
\]
good groups. Even allowing up to $d-1$ modulated groups in each column, the tensor-coordinate supports belonging to different deficits are disjoint. For a fixed deficit, the columns before the basis change are distinct characters multiplied pointwise by the same nowhere-zero vector. They are independent because the characteristic is different from $\ell$. This gives full column rank at the specialization and hence over the rational function field. The specialization is only a proof of rank: its choice may vary with the characteristic and it will not be used to evaluate the protocol.

\emph{From Laurent rank to a finite integer system.} Expand translations in the integer box into a matrix $A$, with rows $(g,Y)$ and columns $(h,\eta,B)$:
\begin{equation}\label{eq:translation}
 A_{(g,Y),(h,\eta,B)}=\omega^{-\eta\cdot g}[Y=B+h v(g)].
\end{equation}
Include all possible translated addresses, for instance all integer $Y\in[-B_{\max}-H_*,B_{\max}+H_*]^{kf}$. In particular, addresses that leave the original noise box must not be discarded. If a column relation has coefficients $c_{h,\eta,B}$, collect them into Laurent polynomials $c_{h,\eta}(T)=\sum_B c_{h,\eta,B}T^B$. By retaining every output address, the relation gives precisely $\mathcal M c=0$. Thus $A$ has full column rank over every coefficient field used above.

The desired equations have the form $A^{\mathsf T}P=\Delta t$, where the entries of $t$ are $\ell^k[\eta=0][h=0]$. Expand the unknowns and equations in the integer basis of $O_\ell$ to obtain an integer matrix $D$. It has full row rank over $\mathbb Q$. For every prime $p\ne\ell$, the algebra $O_\ell\otimes\overline{\F}_p$ splits into the product associated with the primitive images of $\omega$ (the cyclotomic polynomial has distinct roots). The rank established separately for each image implies that $D\bmod p$ is surjective. Hence the finite abelian group $\operatorname{coker}D$ is $\ell$-primary.

Choose a nonzero maximal square minor of $D$, with determinant of absolute value $t_0=\ell^j u$, $\gcd(u,\ell)=1$. Its adjugate shows that $t_0$ annihilates the cokernel. Multiplication by $u$ is invertible on this finite $\ell$-primary group. It follows that $\Delta=\ell^j$ alone annihilates the cokernel; no other prime need divide the scale. This gives an integer solution to the required equations.

For completeness, the solution can be found using integer matrix normal forms, or without factoring $t_0$ as follows. Obtain $DX\equiv I\pmod u$ by modular elimination. Such a right inverse exists since the reduction of $D$ is onto modulo every prime divisor of $u$. In each pivot row, extended Euclidean column operations combine the entries into one whose gcd with $u$ is one. Normalize that entry and eliminate its row and column, then recurse on the remaining submatrix. If $u=1$, take $X=0$. Use the signed adjugate of the chosen minor, inserted into the corresponding rows of a rectangular matrix $Z$, so $DZ=t_0 I$. Then
\[
 D\left(\Delta X+Z\frac{I-DX}{u}\right)=\Delta I.
\]
The expression inside the parentheses is integral. Multiply by the integer-coordinate vector of $t$ to obtain the table. The matrix dimensions are bounded by
\[
 \ell^{O(k)}(H_*+1)(2B_{\max}+2H_*+1)^{kf}.
\]
Its entries before solving are bounded integers. Hadamard's inequality bounds the bit lengths of the minor and its adjugate by a polynomial in the matrix description length. Exact elimination, the modular operations, and the resulting multiplication take polynomial bit time in that description length. The claimed bounds follow. In particular, this is a single integer table, independent of the eventual database field.
\end{proof}

\section{The short-probe stage}\label{sec:late}
We now combine the deficit table with the physical support-cancelling code. The two codes serve different purposes: the auxiliary prime residue strings in Lemma~\ref{lem:table} prove the table exists; the linear code below ensures that the table's remaining Fourier modes cancel many coordinates of the parent frequency.

\subsection{Reading a complete subword in one row}
Use the parameters $J,e,k,d$ of Lemma~\ref{lem:table} in the branch under consideration. Set $s=32(\ell-1)e$ and use the matrix of Lemma~\ref{lem:code} with $e$ rows. A physical group consists of $s$ nonzero coordinates of a parent frequency; a full row consists of $J$ disjoint physical groups and has width
\[
 K_{\mathrm{row}}=Js.
\]
The dictionary now contains all $s$-subsets, their nonzero frequency patterns, and each of the $e$ scalar rows of the code. Thus for the group $B'$ we use $g_{B'}$ of \eqref{eq:local-code}, now of dimension $e$, but mask each of its logical entries separately. For each old letter $\gamma$ and logical position $v$ of a dictionary group, send the $f$ integer coordinates of
\begin{equation}\label{eq:late-mask}
 y_{v,\gamma}=\beta_{v,\gamma}+x_\gamma\omega^{g_v(u)}\pmod M
\end{equation}
coordinatewise. The raw masks are again fresh independent uniform residues; the modulus $M=2^w$ and cut-point mechanism are unchanged. Distinct full rows can use the same public dictionary of small-group probes, rather than a dictionary of whole rows.

For a complete subword $W'$ of length at most $H_*$, use the $k$ logical entries in one row to form the following public vector in $O_\ell^k$ at candidate cut $c$:
\begin{equation}\label{eq:latepub}
 Y^c_v(u,y)=\sum_{\substack{\gamma\text{ in }W'\\\gamma\ne\star}}
        \big(\omega^{g_v(u)}-L_c(y_{v,\gamma})\big).
\end{equation}
Here and subsequently $L_c$ is applied coordinatewise to integer residues and the result is read in the ring basis. The first server needs only $u$, the received offsets $y$, and the candidate $c$. In particular it does not need $\beta$ or the hidden bits. For the honest cut, the result equals
\begin{equation}\label{eq:lateformal}
 Y_v=h\omega^{g_v(u)}+B_v,\qquad
 h=\sum_{\substack{\gamma\text{ in }W'\\\gamma\ne\star}}(1-x_\gamma),\qquad
 B_v=-\sum_{\substack{\gamma\text{ in }W'\\\gamma\ne\star}}L_{c_j}(\beta_{v,\gamma}).
\end{equation}
All terms in the noise $B$ are independent of the varying public address once the honest seed is fixed. Take $B_{\max}=8MH_*$; this bounds the noise coordinates, including all partial sums needed below. The enlarged box from Lemma~\ref{lem:table} also contains the addresses in \eqref{eq:latepub} for every candidate cut, since every summand has coordinates of absolute value at most $2M+1$. Thus the public table lookup is defined even for an incorrect candidate. More generally we take the table to be zero outside its specified box.

Applying Lemma~\ref{lem:table}, the function on the row's logical input $g$ at the honest seed satisfies
\begin{equation}\label{eq:subword}
 P_g(B+h v(g))=\Delta\wordval{W'}(X)+E(g),
 \qquad \widehat E(\eta)=0\quad\text{if }\gw(\eta)<d.
\end{equation}
The notation on the left denotes the integer coordinate vector of \eqref{eq:lateformal}. The empty subword has deficit zero. Each remaining error frequency involves at least $d$ logical groups. On pulling it back to the row's physical coordinates, Lemma~\ref{lem:code} and \eqref{eq:local-code} give cancellation of at least $ds/8$ coordinates after multiplication by the parent character.

\subsection{Combining rows without losing the spectral guarantee}
Fix a frequency $t$ of weight $r\ge8K_{\mathrm{row}}$. Partition its support into $m=\lfloor r/K_{\mathrm{row}}\rfloor$ full rows and a remainder. Split the parent word into $q=mb_m$ consecutive groups and use the integer isolation tests of Section~\ref{sec:isolation}. The ideal row polynomial is still \eqref{eq:row}. Expand each factor of the row polynomial by choosing a constant or one of its allowed group products. A complete choice of the $L$ slots gives an integer weight times the product of the concatenated selected groups, of length at most $L\lceil H_j/q\rceil$.

For each such choice apply \eqref{eq:subword} \emph{once to the entire subword}. Sum the estimates with their integer weights, obtaining $\Delta F_b(g)+E_b$ for row $b$. The error still has no Fourier mode of group weight below $d$ in that row, by linearity. It would not suffice to estimate the individual factors and multiply their estimates within a row: products of two high-frequency errors in the same group can bring back a low-frequency mode, including the zero mode. Using one table lookup for the full subword is essential.

Use the homogenized threshold polynomial
\begin{equation}\label{eq:homogenized}
 \mathcal J_m^{(\Delta)}(Y)=\Delta^m\mathcal J_m(Y/\Delta)
       =\sum_{I\subseteq[m]} a_I\Delta^{m-|I|}\prod_{b\in I}Y_b.
\end{equation}
All coefficients are integral; the quotient notation in the middle is only a description of the polynomial, not an operation in the circuit. By Lemma~\ref{lem:threshold}, at the honest seed the ideal signal is $\Delta^m\wordval{W}(X)$, and each surviving error term uses at least $m/4$ distinct rows. This follows by applying the lemma to $F_b(g)+E_b/\Delta$ over the auxiliary fraction field and clearing denominators; distinct row errors are never multiplied twice within a row. The disjoint physical supports of the rows make the support losses additive. Denote the public homogenized estimate by $G^c_{W,t}(u,y)$, and its formal version by $\widetilde G_{W,t}(\xi,X)$, specified below. The residual
\begin{equation}\label{eq:lateresidual}
 \chi_t(\xi)\left(\Delta^m\wordval{W}(X)-\widetilde G_{W,t}(\xi,X)\right)
\end{equation}
on honest labels has Fourier support only at frequencies satisfying
\begin{equation}\label{eq:latedrop}
 \supp\eta\subseteq\supp t,\qquad
 |\supp\eta|\le r-mds/32\le r\left(1-\frac{d}{64J}\right).
\end{equation}
The last inequality uses $m\ge r/(2Js)$. This is a constant-factor decrease since $d/J$ is bounded below by a positive absolute constant. Frequencies of weight less than $8K_{\mathrm{row}}$ pass through unchanged.

\subsection{A formal expansion and its length}\label{sec:latewords}
A table lookup is not itself a low-degree polynomial in the old hidden bits and mask bits. We instead give it an ordered-word expansion that agrees with it at every honest assignment, and whose evaluation can be generated without enumerating all the words. For each fixed Fourier evaluation point $\xi$, for every selected row and each of its selected slots, read the old positions in order. For every non-padding letter, guess its bit value and the $k f(w+1)$ bit values of the raw masks and flags for this letter in the row. With each guessed bit $\epsilon$ of label $\nu$, emit the linear form
\begin{equation}\label{eq:guess}
 I_{\nu,\epsilon}(X)=\begin{cases}X_\nu,&\epsilon=1,\\X_\star-X_\nu,&\epsilon=0.\end{cases}
\end{equation}
Expand each such linear form into letters at its own output position. Accumulate the integer coordinates of $B+h v(g(\xi))$ using the guessed values and \eqref{eq:formal-lift}. Once all slots in a row have been processed, the coefficient of the emitted word is multiplied by the corresponding table value $P_{g(\xi)}(Y)$, with all unassigned slots contributing their constant weights. For the threshold term $I$ combine the contributions of its rows with the factor $a_I\Delta^{m-|I|}$. Padding letters contribute nothing to the deficit or noise. They may be omitted from the emissions, with the result padded at the end. Fix one output order: old position, then slot, then bit (in a public order of the row coordinates). Every visit, including a repeated visit to the same label, has its own guessed bit and its own output position.

On honest bit labels, only the matching guess at each visit survives scalar evaluation. Consequently the resulting formal sum has exactly the value of \eqref{eq:lateformal} and the table-based estimate on those labels. On non-Boolean virtual inputs, however, different ordered representations need not agree. In particular, one cannot merge guesses of repeated labels into one. The expansion just specified, not a simplified polynomial, is used by the generator. The public evaluation uses \eqref{eq:latepub} directly and never guesses or reads the original masks at this step.

For each threshold term, at most $mL\lceil H_j/q\rceil$ letter occurrences are visited. Thus the output length is at most
\begin{equation}\label{eq:latewordlength}
 (1+k f(w+1))mL\lceil H_j/q\rceil
 \le C_0(1+k f(w+1))H_j,\qquad C_0=2^{16},
\end{equation}
using $H_j\ge q$. We choose the next word length to be at least this bound. The same padding convention applies to the signal term of \eqref{eq:lateresidual} and to pass-through words. It is enough to bound each complete subword length by $H_*$, not the number of its possible assignments. The parameters in Section~\ref{sec:parameters} ensure this as well as a bound on every emitted word length.

\section{The integer recursion and recovery}\label{sec:recursion}
We give a precise layer recurrence. All coefficients in the recurrence lie in $O'$; values in $O_\ell$ from the short-probe stage are embedded by $\omega=\zeta^{K_\ell/\ell}$. The notation suppresses $\ell$ when a single branch is fixed. Let $R_0$ be the number of initial layers, $R_1$ the number of short-probe layers, and $R=R_0+R_1$. Their values will be fixed shortly. A coefficient $B^j_{t,z}$ is an ordered-word sum with labels $\Gamma_j\cup\{\star\}$ and word length $H_j$. Initialize it by
\[
 B^0_{t,z}=\ell^n C^0_{t,z}
\]
in the representation described after \eqref{eq:initial}. All later sums are defined by linearity on each parent word and its coefficient, with signal and residual terms padded as necessary. Let $s_j(t)=1$ for an active initial-stage frequency, and $s_j(t)=\Delta^{m(t)}$ for an active short-probe-stage frequency, where $m(t)$ is its number of full rows. Set the common signal scale $S_j=1$ in the initial stage and $S_j=\Delta^n$ in the short-probe stage. Since $m(t)\le n$, the integer multiplier $S_j/s_j(t)$ is a nonnegative power of $\Delta$ in the latter stage (and one in the former). This choice is public and makes the normalization uniform across all parent frequencies at a layer.

For an active parent frequency $t$ and parent word $W$, define its public contribution at cut $c$ by
\begin{equation}\label{eq:publictransition}
 \ell^n\frac{S_j}{s_j(t)}\chi_t(u)G^c_{W,t}(u,y_j).
\end{equation}
Its formal contribution to the next coefficient at a permitted child frequency $\eta$ is
\begin{multline}\label{eq:recurrence}
 \ell^{n-r}\frac{S_j}{s_j(t)}
 \sum_{\xi\in\F_\ell^{\supp t}}\chi_{-\eta}(\xi)\chi_t(\xi)\\
 \cdot\left(s_j(t)\wordval{W}(X)-\widetilde G_{W,t}(\xi,X)\right),
 \qquad r=|\supp t|.
\end{multline}
Here the variables outside $\supp t$ are immaterial. Permitted children are precisely those obeying \eqref{eq:earlydrop} or \eqref{eq:latedrop}, respectively. The expression in parentheses uses the ordered expansions of Sections~\ref{sec:early} and \ref{sec:latewords}; the notation $\wordval{W}$ in a formal sum means the padded signal word. The scalar Fourier weight multiplies the word coefficients. All other children receive zero from this parent. For a nonactive frequency, there is no public contribution and its entire word sum, padded and multiplied by $\ell^n S_j$, is passed unchanged to the same frequency. Different parent contributions to a given child are added. These rules define $B^{j+1}_{\eta,z}$ without any divisions in the coefficient ring.

Let $P^j_{c,z}(u,y_j)$ be the sum of \eqref{eq:publictransition} over the active parent words weighted by their coefficients in $B^j_{t,z}$. These coefficients are fixed formal coefficients, not values at hidden bits. Only the replacement of each word uses the actual query. The formal coefficient lists themselves depend on $N$, the branch and the unit column $z$, but not on any seed, actual query or target. For the actual seed $\rho$ (including its deterministically computed flags) let
\[
 Z_j(u,\rho,z)=\sum_t\chi_t(u)B^j_{t,z}(\rho).
\]
Put $L_j=\ell^n S_j$. For every honest seed, \eqref{eq:earlydrop} and \eqref{eq:latedrop} ensure that no nonzero residual Fourier coefficient is discarded in \eqref{eq:recurrence}. Fourier inversion on the parent's $r$ coordinates, together with the honest cut identity, yields
\begin{equation}\label{eq:layeridentity}
 P^j_{c_j,z}(u,y_j)+Z_{j+1}(u,\rho,z)=L_j Z_j(u,\rho,z).
\end{equation}
Indeed, the factor $\ell^{n-r}$ in the residual gives the ordinary Fourier coefficient multiplied by $\ell^n$, and the factor $S_j/s_j(t)$ makes both sides use the same signal scale. The pass-through case gives the identity directly. This is a characteristic-zero equality between integer-ring values, not a division performed by the protocol.

Iterating \eqref{eq:layeridentity}, and recalling that $Z_0=\ell^n[i=z]$, gives the integer-ring equality
\begin{equation}\label{eq:telescope}
 \sum_{j=0}^{R-1}\left(\prod_{h=j+1}^{R-1}L_h\right) P^j_{c_j,z}(u,y_j)
    + Z_R(u,\rho,z)=Q_\ell[i=z],\qquad
 Q_\ell=\ell^n\prod_{j=0}^{R-1}L_j.
\end{equation}
By construction $Q_\ell$ is a pure power of $\ell$. The terminal supports, as established in the next section, are all less than $8K_{\mathrm{row}}$; write $\mathcal T_\ell$ for this set of frequency indices (including the zero index). Taking the constant power-basis coordinate $\pi$ of \eqref{eq:telescope}, define
\begin{align*}
 A_{\ell,j,c,z}(\tau)&=\pi\left(\left(\prod_{h=j+1}^{R-1}L_h\right)P^j_{c,z}(u,y_j)\right),\\
 B_{\ell,\eta,z}(\rho)&=B^R_{\eta,z}(\rho)\in O',
\end{align*}
where $\tau$ is the entire first-role prefix. Then
\begin{equation}\label{eq:columnidentity}
 \sum_{j<R} A_{\ell,j,c_j,z}(\tau)+
 \sum_{\eta\in\mathcal T_\ell}\pi\big(\chi_\eta(u)B_{\ell,\eta,z}(\rho)\big)
 =Q_\ell[i=z].
\end{equation}
The first role evaluates the public quantities at all candidate cuts. The second evaluates terminal coefficient coordinates from the seed and its flags. The client chooses the honest cuts and combines terminal coordinates with its known characters. In each branch these give $Q_\ell x_i$ upon weighting every unit-column identity by $x_z$ and adding. Since $\gcd(Q_2,Q_3)=1$, fixed integer coefficients $\lambda_2,\lambda_3$ satisfy
\[
 \lambda_2Q_2+\lambda_3Q_3=1.
\]
We can multiply the branch replies by these coefficients in advance. Equation~\eqref{eq:columnidentity} holds as an integer identity on every seed and column. Interpreting it in the database field by the canonical map $\Z\to F$ therefore gives exactly $x_i$. The fact that one of the scales vanishes in characteristic two or three causes no difficulty: the combined integer identity never divides by either scale in $F$.

\section{Parameters and termination}\label{sec:parameters}
Let $v=\lceil\log_2(a+2)\rceil$ and take $w=a^4$. We specify the parameters for sufficiently large $N$; the final paragraph gives a uniform convention for the remaining sizes. Use
\[
 R_0=\lceil2048\log_2(a+2)\rceil,\qquad
 H_0=n(a+2),\qquad H_{j+1}=2^{16}H_j\quad(j<R_0).
\]
For each branch let $K_\ell$ be the smallest pure $\ell$-power strictly larger than $H_{R_0}$. Then $H_{R_0}=n\operatorname{poly}(a)$, $k_{0,\ell}=\log_\ell K_\ell=\Theta(a)$ and $s_{0,\ell}=32(\ell-1)k_{0,\ell}=\Theta(a)$. At any active layer the number of groups $q=m\lceil\log_2(2m)\rceil$ is at most $H_0\le H_j$, and $L\lceil H_j/q\rceil\le 8192 H_j\le H_{j+1}<K_\ell$. Thus all initial-stage spectral arguments hold with this single root order.

It is important to record a deterministic bound on the support at each stage, not just the decrease along one honest execution. For each branch define the support caps $b_{\ell,j}^{\mathrm{cap}}$ by
\begin{equation}\label{eq:earlycap}
 b_{\ell,0}^{\mathrm{cap}}=n,\qquad
 b_{\ell,j+1}^{\mathrm{cap}}=\max\left\{8s_{0,\ell}-1,
                \left\lfloor\frac{63 b_{\ell,j}^{\mathrm{cap}}}{64}\right\rfloor\right\}
 \quad(j<R_0).
\end{equation}
Every retained edge in the formal recurrence respects these caps: active edges obey \eqref{eq:earlydrop}, and inactive edges preserve their support below $8s_{0,\ell}$. In particular, coefficients above the cap are identically zero as ordered-word sums, regardless of virtual inputs. Since $2048\log_2(64/63)>46$, for large $n$ both branches satisfy
\begin{equation}\label{eq:preprune}
 b_{\ell,R_0}^{\mathrm{cap}}\le \lfloor n/a^{10}\rfloor.
\end{equation}
This first stage is the reason the later counter-based generator will still have polynomial cost in $N$.

For the short-probe stage take $b=\lceil C a v\rceil$ for a sufficiently large absolute constant $C$, set $H_*=2^b$, and use the parameters $J,e_\ell,k_\ell,d$ of Lemma~\ref{lem:table}. In particular, $J$ and $d$ are common to both branches, $k_\ell=Je_\ell=\Theta(a v)$, $e_\ell=\Theta(v)$, and $s_\ell=32(\ell-1)e_\ell$. Put
\[
 K_{\mathrm{row},\ell}=Js_\ell=\Theta(a v),\qquad
 R_1=\left\lceil128a J/d\right\rceil=O(a),\qquad R=R_0+R_1.
\]
Choose the same word lengths in both branches by setting, for $R_0\le j<R$,
\begin{equation}\label{eq:Hlate}
 H_{j+1}=C_0\big(1+\max_{\ell=2,3}k_\ell(\ell-1)(w+1)\big)H_j,
 \qquad C_0=2^{16}.
\end{equation}
Equations~\eqref{eq:latewordlength} and \eqref{eq:Hlate} bound every emitted word and every complete subword to be passed to a table. In fact
\[
 \log H_R=\log H_{R_0}+R_1\log\big(C_0(1+\max_\ell k_\ell(\ell-1)(w+1))\big)
          =O(a v).
\]
For any fixed $C$, $\log b/\log a\to1$; the leading asymptotic coefficient in this estimate can be bounded independently of $C$. Choosing $C$ sufficiently large therefore ensures $H_R\le H_*$. Also, $B_{\max}=8\cdot 2^w H_*$ has $\log B_{\max}=O(w+b)$. The required tables can be generated in $2^{O(k_\ell(w+b))}=2^{o(n)}$ bit time, since $a=\Theta(\log n)$.

For $j\ge R_0$ the caps continue by
\begin{equation}\label{eq:latecap}
 b_{\ell,j+1}^{\mathrm{cap}}=\max\left\{8K_{\mathrm{row},\ell}-1,
        \left\lfloor\left(1-\frac{d}{64J}\right)b_{\ell,j}^{\mathrm{cap}}\right\rfloor\right\}.
\end{equation}
For sufficiently large $n$, $8K_{\mathrm{row},\ell}-1\le\lfloor n/a^{10}\rfloor$ as well. Once a support is inactive it stays inactive within this stage. An active chain cannot persist through all $R_1$ layers with positive support, since
\[
 n\left(1-\frac{d}{64J}\right)^{R_1}\le n\exp(-2a)<1.
\]
It follows that the terminal frequency set may be taken to be
\begin{equation}\label{eq:terminalset}
 \mathcal T_\ell=\{t\in\F_\ell^n:|\supp t|<8K_{\mathrm{row},\ell}\}.
\end{equation}
Here $\exp$ uses the natural base. Along any retained chain, the sum of weights of active initial-stage parents is at most $64n$ and that of active short-probe parents is $O(n/a^{10})$, by the geometric bounds \eqref{eq:earlydrop}, \eqref{eq:latedrop} and \eqref{eq:preprune}. Both bounds are independent of the seed.

\paragraph{Uniform parameter selection and small instances.}
One may fix a sufficiently large absolute $C$ once and for all, or choose $b$ by doubling starting at $\lceil av\rceil$ until the displayed word-length bound $H_R\le 2^b$ holds with the explicit parameters. The latter rule requires only a bounded number of doublings for large $n$. It is enough to try $b\le a^3$, checking the supply of auxiliary primes, the code and support widths, $d>0$, the interface capacities of Section~\ref{sec:communication}, and the cap inequalities above. All checks depend only on $N$ and occur before the large tables or transition systems are constructed. If they fail, or if $N=1$, use the trivial protocol with constant queries and an equal-width reply containing the entire database; the client selects its target entry. The preceding bounds and Section~\ref{sec:communication} show that this exception occurs only for finitely many $N$. It does not require any information about the field.

\section{Complete privacy and the four message lengths}\label{sec:communication}
We now describe the complete messages, rather than just counting the cost of one layer. The allocation is deliberately simple: every current genuine label is masked against every dictionary probe, even if some combinations never occur in the formal recurrence. This keeps the label names, dictionary and message layout entirely independent of the seed and target.

For branch $\ell$, let $h_{\ell,j}=|\Gamma_j|$ (not the word length $H_j$), and let $D_{\ell,j}$ be the number of scalar mask coordinates per genuine letter. The two dictionaries give
\begin{equation}\label{eq:dictionary}
 D_{\ell,j}=\begin{cases}
 \varphi(K_\ell)\binom{n}{s_{0,\ell}}(\ell-1)^{s_{0,\ell}},&j<R_0,\\[2pt]
 (\ell-1)e_\ell\binom{n}{s_\ell}(\ell-1)^{s_\ell},&j\ge R_0.
 \end{cases}
\end{equation}
In the first case one ring-valued probe has $\varphi(K_\ell)$ coordinates. In the second, a physical group has $e_\ell$ logical entries, each with $\ell-1$ coordinates. All possible physical groups and nonzero patterns are enumerated, even if they induce equivalent probes. Distinct large rows reuse this small-group dictionary, so the subset size in the second line of \eqref{eq:dictionary} is $s_\ell$, not $K_{\mathrm{row},\ell}$.

Define
\begin{equation}\label{eq:labels}
 h_{\ell,0}=n,\qquad p_{\ell,j}=h_{\ell,j}D_{\ell,j},\qquad
 h_{\ell,j+1}=h_{\ell,j}+(w+1)p_{\ell,j}.
\end{equation}
There are $p_{\ell,j}$ scalar masks at layer $j$, each contributing $w$ raw bits and one deterministic flag to the label set. Each branch has $n$ initial bits, so the total number of independent fair bits sampled is
\begin{equation}\label{eq:U}
 U=2n+w\sum_{\ell=2,3}\sum_{j=0}^{R-1}p_{\ell,j}.
\end{equation}
The first-role query consists of both shifted binary addresses followed by the corresponding masked residue bits of every layer. It has $U$ bits, in a public fixed order. The second-role query contains both initial masks and all raw masks, also $U$ bits. No flag or honest cut is transmitted. The actual queries include one extra fixed role bit per server, to select the appropriate computation in the common answer circuit.

\paragraph{Privacy of the complete queries.}
For a fixed target $i$, the second-role query is uniform by definition. To prove the first-role query is uniform, consider the map from the raw seed to the complete first-role prefix in one branch. Given any prefix, recover $\alpha=u\oplus i$. At the start of each layer, all honest old labels are now known. For each probe coordinate, invert the shift \eqref{eq:mask} by subtracting $x_\gamma f(u)$ modulo $M$. This recovers every raw mask in that layer. Compute the deterministic cut from these masks, and then the new flags. Continue through all layers. The condition $M>2p_{\ell,j}$ ensures that the cut is defined for \emph{every} possible seed. This algorithm inverts the prefix map on all bit strings of the fixed length, so the map is a bijection. A uniform seed therefore induces a uniform complete prefix, not merely uniform probe marginals. Independent seeds in the two branches give a uniform concatenation. The appended role bit is fixed for each server and independent of $i$. Thus the entire view of each server, including its query across all branches and layers, has a distribution independent of the target. Replies are deterministic functions of that query and the fixed database.

\paragraph{Download.}
For the first role, one native field element suffices for each branch, layer and candidate cut: weight the column quantities $A_{\ell,j,c,z}$ in \eqref{eq:columnidentity} by the database and sum, including the fixed B\'ezout multiplier. The logical reply length is
\begin{equation}\label{eq:A}
 A=\sum_{\ell=2,3}\sum_{j=0}^{R-1}(2p_{\ell,j}+1).
\end{equation}
The second role does not need to send an entire power-basis vector per terminal frequency. Let $T_\ell=|\mathcal T_\ell|$; explicitly,
\[
 T_\ell=\sum_{t=0}^{\min(n,8K_{\mathrm{row},\ell}-1)}
          \binom nt(\ell-1)^t.
\]
In the binary branch the terminal character is $1$ or $-1$, so one constant coordinate per frequency suffices. In the ternary branch write $g_0=K_3/3$, so $O'=\Z[Z]/(Z^{2g_0}+Z^{g_0}+1)$ and $\omega=\zeta^{g_0}$. If $B=\sum_j B_j\zeta^j$, its constant coordinates under the three possible characters are
\[
 \pi(B)=B_0,\qquad \pi(\omega B)=-B_{g_0},\qquad
 \pi(\omega^2 B)=B_{g_0}-B_0.
\]
These identities follow by reduction in the power basis. Thus the zero frequency needs only $B_0$, and each other frequency at most two entries, namely $B_0$ and $B_{g_0}$. As before the database-weighted coordinate is transmitted, with the branch's B\'ezout multiplier absorbed into it. The second logical reply length is
\begin{equation}\label{eq:V}
 V=T_2+2T_3-1.
\end{equation}
For each actual query the client knows $u$ in each branch and can determine the character at each terminal frequency, hence can combine these entries to realize the terminal sum of \eqref{eq:columnidentity}. It also knows the honest cut for each layer. This completes reconstruction with no further communication.

Let $W_{\mathrm{out}}=\max(A,V)$. Pad the two replies to this common length. A single circuit computes the two logical padded answers on the same $U$ query-bit positions and uses the role bit to select them coordinatewise. Its public computation uses those positions as shifted addresses and offsets; its seed computation uses them as original seed bits. The public path has no access to the second server's query. This implementation has the following exact four message lengths.
\begin{center}
\begin{tabular}{@{}lc@{}}
\toprule
Message & Native field elements\\
\midrule
Client to first server (role and masked prefix) & $U+1$\\
Client to second server (role and original seed) & $U+1$\\
First server to client & $W_{\mathrm{out}}$\\
Second server to client & $W_{\mathrm{out}}$\\
\bottomrule
\end{tabular}
\end{center}
In particular, $C(N)=2(U+1)+2W_{\mathrm{out}}$. The logical replies are computed linearly in the database, including the common circuit's role selection at any fixed query.

\paragraph{Asymptotics.}
From \eqref{eq:dictionary}, $\log D_{\ell,j}=O(a^2)$ in the initial stage, since $s_{0,\ell}=\Theta(a)$, $\log n=O(a)$ and $\log\varphi(K_\ell)=O(a)$. In the short-probe stage, $s_\ell=\Theta(v)$, so $\log D_{\ell,j}=O(a v)$. The recurrence \eqref{eq:labels} multiplies the number of labels by $1+(w+1)D_{\ell,j}$, whose logarithm satisfies the same respective bounds. Therefore
\[
 \log(U+1),\ \log(A+1)=O(R_0 a^2+R_1 a v)=O(a^2 v).
\]
Similarly $K_{\mathrm{row},\ell}=O(a v)$ gives $\log(T_\ell+1)=O(a^2 v)$, by bounding each binomial coefficient by the corresponding power of $n$. We obtain $\log C(N)=O(a^2v)=O(a^2\log a)$, as claimed. In particular $\log p_{\ell,j}=O(a^2v)=o(w)$, so $2^w>2p_{\ell,j}$ simultaneously for all layers for sufficiently large $N$.

For the actual allocation here this upper bound on the logarithm of the communication is tight in order: $s_{0,\ell}=\Theta(a)$ implies $\log\binom n{s_{0,\ell}}=\Theta(a^2)$, and $R_0=\Theta(v)$. Even just the cumulative label growth through the initial stage forces $\log U=\Omega(a^2v)$, since the raw masks generating those new labels are included in the uploads. This is a statement about the specified allocation, not a lower bound on all arithmetic PIR protocols.

The remaining issue is uniformity: a formal word sum may contain far too many words for an explicit expansion. Appendix~\ref{app:generator} constructs all the required arithmetic circuits in $2^{O(n)}$ bit time. Together with the integer recovery in Section~\ref{sec:recursion}, the privacy and message counts above then prove Theorem~\ref{thm:main}.

\section{A consequence of Ragavan's lower bound}\label{sec:lower}
The strictly arithmetic construction of Theorem~\ref{thm:main} uses linear answers and a linear reconstruction after the client's control information is fixed. Strictly arithmetic circuits need not satisfy either linearity condition. Nevertheless, for a perfectly correct all-field protocol with no division or zero-check gates, the polynomial identity behind correctness gives an exact linearization over $\F_2$. With perfect privacy this lets us apply Ragavan's lower bound for linear reconstruction \cite[Definition~11.1 and Theorem~11.9(1)]{ragavan} without changing the query distribution or the four message lengths.

\begin{corollary}\label{cor:lower}
Any perfectly private, zero-error one-round, two-server arithmetic PIR family whose common circuits work over every finite field and use no division or zero-check gates has total communication at least $\Omega((\log N)^2/\log\log N)$ native field elements, already when evaluated over $\F_2$. The same conclusion holds if the common circuits additionally admit independently and uniformly sampled field coins, with a fixed number of such coins and correctness for all seeds.
\end{corollary}
\begin{proof}
Keep the original sampler and its complete query distributions over $\F_2$. Fix a target $i$ and one seed in the binary protocol, including the realized values of any field coins. Regard the replies for the two resulting queries $q_1,q_2$ as polynomial vectors $A_1(X),A_2(X)$ in the database variables $X=(X_1,\ldots,X_N)$ over $\F_2$. Let $D$ be the reconstruction polynomial after fixing the target and all the client's control information.

Embed those same seed values into a sufficiently large extension $\F_{2^m}$. They are still admissible seed values (in particular, each such field-coin value is possible). Since the circuits are the same over both fields and the seed values have been fixed, the embedded queries are exactly the evaluations of the extension-field query circuits on that seed. Correctness on every extension-field database implies that
\[
 D(A_1(X),A_2(X))=X_i
\]
as a polynomial identity. Indeed, choose the extension larger than the degree in each variable of the polynomial difference and apply the univariate root bound successively to the variables. No claim about privacy after resampling in the extension field is used here.

Let $M_j(q_j)$ be the Jacobian of the reply vector for query $q_j$ at the zero database, and let $\lambda_j$ be the row vector of partial derivatives of $D$ with respect to that reply, evaluated at $(A_1(0),A_2(0))$. Formal differentiation of the polynomial identity gives
\[
 e_i^{\mathsf T}=\lambda_1M_1(q_1)+\lambda_2M_2(q_2).
\]
All entries are in $\F_2$. The matrices $M_j(q_j)$ are functions of the individual queries alone, whereas the reconstruction vectors can depend on the target and seed. Replace each server's answer by $M_j(q_j)X$, at the same width, and reconstruct by these vectors. The resulting binary PIR has the same query sampler, perfect privacy, zero error on every seed, and exactly the same four message lengths. It has linear reconstruction. Each transported field element is a single bit, so Ragavan's Theorem~11.9(1) \cite{ragavan} gives the claimed lower bound.
\end{proof}
This is a transfer of Ragavan's existing bound, not a new asymptotic lower bound. Its scope is the division-free, zero-check-free all-field model with perfect privacy and correctness. In contrast, AIS give a linearization on sufficiently large prime fields that allows an additional correctness or privacy error \cite[Theorem~5.2]{ais}; their Remark~5.4 invokes it to extend their characterization partially to circuits with division or zero-check gates. That result is distinct from the exact binary transfer above, which does not establish the same lower bound for the full arithmetic model. The corollary is also distinct from the allocation-specific communication observation in Section~\ref{sec:communication}; neither lower bound matches our upper bound in asymptotic order.

\subsection{The general model with error and arbitrary native queries}
The exact transfer above uses correctness on every embedded binary seed and the polynomial identity obtained from correctness in all extensions. It is important not to use this argument for the protocol of Theorem~\ref{thm:quadratic}, or for general arithmetic PIR protocols with negligible error. In particular, a field-native sample that is uniform over a large extension need not have a query law related to the law of the same circuit over $\F_2$.

For example, consider a native masked dot-product protocol in which the two coefficient vectors are uniform binary masks differing by a flip at the target. In characteristic two let the client additionally sample $N$ independent uniform native elements, and attach a common flag precisely when all these elements lie in $\{0,1\}$. When the flag is set, each server returns its dot product if that value is binary and zero otherwise; without the flag the reply is the ordinary dot product. In all other characteristics use the ordinary signed decoding. The flag is independent of the target. The protocol is exact over $\F_2$, and in larger characteristic-two fields the flag event has probability at most $(2/|F|)^N\le2^{-N}$, so it has negligible error and perfect query privacy over all fields. But a flagged binary query with nonzero coefficient vector has generic reply zero as a function of extension-valued database variables: a nonconstant linear form is generically neither zero nor one. For a zero coefficient vector the generic reply is also zero. Thus the generic local Jacobians at the embedded binary names are all zero. This example uses the full gate set and is not a short-communication counterexample to any lower bound; it demonstrates why the exact transfer cannot simply be reused.

In a sufficiently large field, generic rational differentiation of guarded arithmetic traces can yield local row spaces on most of the \emph{actual} query law. This is consistent with the large-field linearization of AIS~\cite[Theorem~5.2 and Remark~5.4]{ais}. However, counting the possible native queries of length $u$ gives $|F|^u$, rather than $2^u$. A curve bound on the logarithm of the number of such names then need not yield the corresponding bound on the number of native elements. Extra restrictions on query names or on their affine dependence on native randomness may recover stronger conclusions in subclasses; we do not assert them for arbitrary native queries. Without these restrictions, the general lower bound we use for negligible-error, statistically private one-round protocols is $\Omega(\log N)$, obtained by restriction to $\F_2$ and the Boolean lower bound of Lee~\cite{lee}. The communication equivalence of Theorem~\ref{thm:bridge} also explains why a stronger bound based only on field-uniformity, without any size restriction, would be a stronger bound for general Boolean PIR. No superlogarithmic lower bound for the general negligible-error, arbitrary-native-query arithmetic model is proved here.

\section{Discussion}
The two constructions distinguish two ways of achieving field-uniformity. The full-model result gives a quadratic logarithmic communication exponent: the large-characteristic branch preserves rational identities through bounded local determinants, and the small-characteristic branch obtains native queries and replies without a representation of the ambient field. The error bound arises only from a low-degree native sample and an overflowing Frobenius span. There is no statistical privacy loss in either branch. It remains open here whether the same $O(a^2)$ logarithmic bound can be attained with zero error on every seed for every field and database. We do not claim that error is necessary.

The strictly arithmetic construction uses the all-field model in an essential way: the table entries and the two normalization identities are integers, and all integer-coordinate operations are performed before or independently of evaluating the database-weighted sums. The pure-power normalization is what allows the same arithmetic circuit to cover both exceptional characteristics as well as all others. It is not necessary to construct a root of unity in the database field, or to recover the bits of a database symbol. The extra factor $\log a$ in its communication exponent can be located quite concretely. The initial $O(\log a)$ layers use dictionaries of logarithmic size $\Theta(a^2)$; the subsequent layers need small groups of width $\Theta(\log a)$, giving logarithmic dictionary cost $O(a\log a)$ at each of $O(a)$ layers; the terminal support threshold is also $O(a\log a)$. This analysis gives a near-quadratic exponent for the strictly arithmetic, zero-error construction, not a barrier to a quadratic one.

The unrestricted-size communication equivalence is separate from both efficient upper bounds. Its compiler can use nonlinear Boolean PIR and preserves complete-query statistical privacy, with a polynomial factor in the error. Its cost of characteristic detection and integer lookup is allowed to exceed polynomial time. The exact Ragavan transfer in Section~\ref{sec:lower}, by contrast, is limited to perfectly private, zero-error all-field protocols without division or zero checks. It is distinct from AIS's large-prime-field linearization with loss and does not settle the lower bound in the full model with error and arbitrary native queries. None of our upper bounds comes with a matching lower bound or a practical crossover size; the polynomial degrees of the generators and evaluators are not optimized.

\paragraph{Use of AI.}
GPT-6.2 Astra assisted in developing the constructions and proofs and in drafting and revising the manuscript. OpenAI Codex was used for independent proof checks and computational tests.

\appendix
\section{The uniform circuit generator}\label{app:generator}
We now give the evaluation algorithm behind the formal recurrence. The concern is not just arithmetic evaluation of a particular word; there can be far too many words to enumerate. The algorithm generates matrices describing weighted finite-state computations on the words, then evaluates the requested quantity by passing those matrices through the recurrence in reverse. The method applies to both stages, and the short-probe stage adds integer counters to the states.

\subsection{Requests on ordered words}\label{app:requests}
For a coefficient $B^j_{t,z}=\sum_W c_W W$ in its formal ordered representation, define an evaluation request by a row vector $l$, column vector $r'$, and a collection of $D\times D$ matrices $M_{p,\gamma}$, one for each position $p\in[H_j]$ and letter $\gamma\in\Gamma_j\cup\{\star\}$. The request returns
\begin{equation}\label{eq:request}
 \mathcal E_{j,t,z}(l,M,r')=
       \sum_W c_W\, l M_{1,\gamma_1}\cdots M_{H_j,\gamma_{H_j}} r'.
\end{equation}
The entries are in the working coordinate algebra, or are circuit values in that algebra. The matrices need not commute. For the ordinary evaluation on honest bits, use width one with $M_{p,\gamma}=x_\gamma$ and $M_{p,\star}=1$. Terminal requests for the second role take these bits from the actual seed and from its computed flags. Coordinate projections are performed after evaluating \eqref{eq:request}.

At $j=0$, expand the $p$-th factor of the initial product $\ell^n C^0_{t,z}$ in \eqref{eq:initial} as
\[
 \omega^{-t_pz_p}X_\star+
     \big(\omega^{-t_p(1-z_p)}-\omega^{-t_pz_p}\big)X_p.
\]
Thus the answer to a request is simply the ordered product of the corresponding linear combinations of $M_{p,\star}$ and $M_{p,p}$ for the first $n$ positions, followed by the matrices for padding. This is the base case of the generator.

For $j>0$, substitute the formal recurrence \eqref{eq:recurrence} into \eqref{eq:request}. For every permitted parent, Fourier point and threshold monomial, build a new evaluation request on the previous layer whose weighted state paths implement the corresponding ordered emission. Sum the resulting evaluations with the integer and character weights from the recurrence. A signal term or an inactive pass-through term simply evaluates the old word and appends the appropriate padding matrices, with the prescribed scalar weight. This handles the padded signal terms even if their aggregate Fourier coefficients happen to vanish. The rest of the appendix describes precisely how to pull back a request through the two types of estimate.

\subsection{Reachability is checked before allocating states}\label{app:prune}
At layer $j$ restrict the list of possible frequencies to those with weight at most $b_{\ell,j}^{\mathrm{cap}}$ from \eqref{eq:earlycap} and \eqref{eq:latecap}. On a reverse call with a specified child, enumerate candidate parents by first checking their support weight and then testing whether their active edge is permitted by \eqref{eq:earlydrop} or \eqref{eq:latedrop}, or whether they have the unique inactive edge to this child. Return zero immediately for a request outside the cap. For the first role's public quantities enumerate only parent frequencies within the cap. \emph{Both of these checks occur before constructing a transition matrix, allocating an integer counter, or branching over Fourier points for that parent.}

The justification is formal: by induction from the initial frequency list, every nonzero coefficient in the defined ordered-word representation is reached by a path of retained edges from an initial frequency. The caps bound all these paths. A discarded parent therefore has zero coefficient as a formal word sum, not just after an honest Boolean evaluation. This matters because requests may have arbitrary position-dependent matrices. In particular, the short-probe stage must never allocate a counter system for a parent of weight $n$ merely to discover later that it is unreachable. Its actual reachable parent weights are at most $n/a^{10}$ by \eqref{eq:preprune} and \eqref{eq:latecap}.

\subsection{Slot allocation in the initial stage}\label{app:early}
Fix an allowed active parent $t$, child $\eta$, Fourier point $\xi$, and threshold subset $I\subseteq[m]$. Fix the associated $m,L,q$ and group partition of the old word. For each $b\in I$ and each factor $e\in[L]$ of that row create a slot $(b,e)$. There are $v_I=|I|L$ slots. Each slot either chooses its constant $1-|S_{b,e}|$ or is assigned to one allowed group $h\in S_{b,e}$. The expansion that would enumerate all allocations directly has up to $(q+1)^{v_I}$ terms. Instead, process old positions in order and keep the following state:
\begin{itemize}
 \item the subset of unassigned slots;
 \item the subset of slots allocated to the currently read group;
 \item the output position $p'$ in the padded word, and the current index in the upper request's state space of width $D$.
\end{itemize}
At the beginning of group $h$, choose a subset of the unassigned slots whose allowed sets contain $h$. Remove these slots from the unassigned set and mark them as the current subset. At each position of that group, for the old letter $\gamma$, visit the marked slots in their fixed order. For a slot in row $b$, the formal replacement \eqref{eq:earlyformal} is a linear combination of letters. Apply the matrix
\begin{equation}\label{eq:earlymatrix}
 \sum_{\nu\in\Gamma_{j+1}\cup\{\star\}}
       [X_\nu]\widetilde D_{b,\gamma}(\xi,X)\,M_{p',\nu},
\end{equation}
and advance $p'$ by one. For $\gamma=\star$ this matrix is just $M_{p',\star}$. At the group boundary clear the current subset. At the end, multiply the weight by the product of the constants for the still-unassigned slots, and apply the upper request's remaining padding matrices. Include the upper request's initial and final vectors at the boundaries. The factor $a_I$ and the Fourier and normalization weights multiply the result.

A full assignment of slots determines exactly one sequence of choices at group boundaries. Once it is fixed, summing over \emph{all} upper-state paths gives exactly the ordered matrix product for that emission, not just one state path through the matrices. Thus the state computation sums the required product for every slot assignment and linear-form expansion. All these operations are linear in the old word weights. This defines the pulled-back request on the old coefficient. The construction can be implemented using a position-specific transition matrix for each old letter: incorporate the group-boundary subset choices, the sequence of matrix applications at that position, and any finalization in their prescribed order, by matrix multiplication and addition. The final padding and unassigned-slot weights can equivalently be put into the terminal vector. Its width is bounded by
\begin{equation}\label{eq:earlywidth}
 D\cdot 4^{v_I}\operatorname{poly}(H_R).
\end{equation}
The transition table itself has $H_j(|\Gamma_j|+1)$ position-letter entries; each is a matrix, not a scalar. In constructing it we count all those entries, along with the subset transitions and the small-step matrix products used in \eqref{eq:earlymatrix}.

For an initial-stage public estimate use the same slot assignment system but multiply by the scalars $D^c_{b,\gamma}(u,y)$ in \eqref{eq:earlypub}, rather than emitting hidden letters. This constructs a scalar evaluation request on $B^j_{t,z}$, with the same bound on the state count. The character and scale in \eqref{eq:publictransition} are applied to its output. The received offsets and the public address are the only query-dependent inputs to this request.

\subsection{Integer counters in the short-probe stage}\label{app:late}
The short-probe stage uses the same slots and group-boundary allocation as Appendix~\ref{app:early}, with the new row widths. For each selected row $b\in I$, add to the state an integer counter vector of $k f$ coordinates, initially zero. It accumulates the address of the table for the \emph{entire} concatenated subword chosen in that row. Its range is a box with coordinate bound $O(M H_*)$; every honest or guessed partial sum fits in this bound. A single counter coordinate is represented by $O(w+b)$ bits (here $b$ in the bound is the table parameter, not a row index). Equivalently, we enumerate the possible integer counter values as state indices. No counter arithmetic on database elements is required.

For fixed $\xi$ and any visit to a genuine old letter $\gamma$ in a slot of row $b$, use the formal guessing rule of Section~\ref{sec:latewords}. It can be implemented as a sequence of small state transitions, as follows.
\begin{enumerate}
 \item Guess the old bit $\epsilon\in\{0,1\}$. Add $(1-\epsilon)v(g)$, in all of the row's logical coordinates, to the row counter. Apply the upper request's matrix for this guessed bit and advance the output position.
 \item For each of the row's mask coordinates, guess the raw bits in order and the flag bit. For a raw bit of place value $2^h$ subtract the guessed value times $2^h$ in that counter coordinate; for a flag subtract the guessed value times $M$. Apply the corresponding upper matrix and advance the output position after each guess.
 \item For a padding letter, skip the visit. Repeat for the next slot and old position, with the output order fixed in Section~\ref{sec:latewords}.
\end{enumerate}
The matrix for a guessed value one of label $\nu$ is $M_{p',\nu}$; the matrix for a guessed value zero is
\begin{equation}\label{eq:zero-matrix}
 M_{p',\star}-M_{p',\nu}.
\end{equation}
Both matrices refer to the \emph{same output position} $p'$ for that guess. The update of the counter uses the guessed bit, not the matrix value. The vector accumulated at the end of a row equals $B+h v(g(\xi))$ for those guesses. At finalization, multiply by $P_{g(\xi)}(Y)$ for the completed counter of each selected row, by the constants of the unassigned slots, and by the upper-request padding matrices. These table values are already generated integer constants at the fixed Fourier point. Multiply also by $a_I\Delta^{m-|I|}$ from \eqref{eq:homogenized} and by the scalar weights of \eqref{eq:recurrence}.

For each fixed slot allocation and sequence of guesses, summing over compatible upper-state paths yields exactly the product of the position-specific upper matrices, with the coefficient given by the accumulated table value. Summing over allocations and guesses is therefore exactly the ordered expansion defined in Section~\ref{sec:latewords}. On scalar honest evaluation all incorrect guesses vanish. For arbitrary matrices we make no assumption of such vanishing: guesses at separate occurrences are independent branches of the formal sum. Identifying repeated visits or replacing \eqref{eq:zero-matrix} by a scalar comparison would give a different request and would not implement the defined recurrence.

The counter system adds at most $2^{O(mk f(w+b))}$ possible states. The other states are the slot subsets, the output pointer and the upper request's state. Thus, including the small-step indices or an intermediate pointer if necessary, the width is at most $D$ times a factor with logarithm
\begin{equation}\label{eq:latewidth}
 O\big(mL+mk f(w+b)+\log H_*\big)
       =O\big(r(w+b+\log n)+b\big),
\end{equation}
where $r=|\supp t|$ is the parent weight. We used $mK_{\mathrm{row}}\le r$, $k f=O(K_{\mathrm{row}})$, and $L=O(\log(2m))$. The old word length, alphabet size, number of bit steps per visit and matrix sizes also enter the cost of generating the whole transition table, as in Appendix~\ref{app:early}. In particular, sequentially processing the guesses uses small-step matrices, avoiding enumeration of all bit guesses for the entire old word.

\paragraph{Public estimates.}
For the first role there is a separate request with width one as the outer evaluation, using slot allocation and the same type of row counter, but with \emph{no formal hidden-bit guesses} at this public stage. For each non-padding letter visited, the transition adds the actual vector of $\omega^{g_v(u)}-L_c(y_{v,\gamma})$ in \eqref{eq:latepub}. The transition between enumerated integer counter states is weighted by the Boolean predicate that the specified new state equals the old state plus that vector. These predicates are computed from the received bits and the candidate cut using ordinary Boolean integer addition and comparison. For a wrong candidate the counters and table still give a well-defined value. At the end of a row, the logical input $g$ is computed from $u$; the public request selects the corresponding table value for its counter state by a Boolean lookup. This yields exactly the product of row estimates for the fixed threshold monomial, using no mask information other than the received offsets $y$. It has the width bound \eqref{eq:latewidth} with outer width one. The reverse evaluation of this request uses the fixed formal coefficients of earlier layers; those earlier substitutions have no actual hidden-seed inputs. Thus all first-role computations are functions of that role's prefix alone.

\subsection{Bounding total generation time}\label{app:time}
We bound both the size of one request and the number of requests. The crucial point is that the reverse computation is only built on the retained support graph of the recurrence, with the early cap tests of Appendix~\ref{app:prune} applied before every state allocation.

First consider the widths. In an initial-stage active transition, $mL=O(m\log(2m))=O(r)$ since $s_0=\Omega(a)$ and $\log(2m)=O(a)$. By \eqref{eq:earlywidth}, the logarithmic increase in width is $O(r+\log H_R)$. In the short-probe stage use \eqref{eq:latewidth}. Inactive and signal transitions require only padding and scalar weights; they add at most $O(\log H_R)$ to the logarithmic bound. Along each retained chain the initial-stage active weights sum to at most $64n$. The short-probe weights sum to $O(n/a^{10})$. Since $w=a^4$, $b=O(a v)$, $R=O(a)$, and $\log H_R=O(b)$, the cumulative logarithmic width is bounded by
\begin{align*}
 O\left(n+\frac{n}{a^{10}}(w+b+\log n)+Rb\right)=O(n).
\end{align*}
The same estimate includes a public estimate at the root: its parent is capped and its active weight may be included in the corresponding geometric sum. Thus every constructed width is at most $2^{O(n)}$. Without the cap check this calculation would not bound the widths actually constructed by an implementation.

For the number of reverse calls, a retained active edge and its local expansion can be specified from a fixed parent of weight $r$ by the child frequency on that support, the Fourier point on that support, the threshold subset, and the choice of signal or estimate term. This uses $O(r)$ bits because $\ell$ is constant and $m\le r$. Slot assignments and bit guesses are handled by the state system rather than separate recursive calls. An inactive edge is unique. From any initial frequency, the number of forward descriptions of legal chains, including the local expansion choices, is at most $2^{O(n)}$, by the sums of active weights above. The initial frequency itself uses $O(n)$ bits; starting and stopping layer choices and the lengths of the descriptions contribute only polynomial overhead or $O(n)$ further bits. Consequently the number of corresponding reverse call paths from a fixed output is also $2^{O(n)}$: every reverse path corresponds to a forward retained path, and a partial path may be counted using its starting frequency and starting layer instead of an initial frequency. For a partial path the same support bounds apply. A reverse step may scan all $\ell^n$ candidate parents, rejecting invalid ones before allocating states; this multiplies the time by at most $2^{O(n)}$ per node, not the number of recursive calls. Public roots additionally enumerate their active parents and threshold subsets, also within this bound.

For every request, the cost of generating the transition entries is polynomial in its width, $H_R$, the alphabet size, the number of small steps and the bit length of the fixed coefficients. The tests of Lemma~\ref{lem:isolation} cost $2^{O(q+m)}\operatorname{poly}(q,m)$ to generate, with $q=O(r)$ in both stages, because the full row widths are at least $\Omega(a)$. The codes of Lemma~\ref{lem:code} can likewise be precomputed. Word lengths satisfy $H_R\le 2^b$ and the alphabet size is bounded by \eqref{eq:labels}, with logarithm $O(a^2v)$. The matrix dimensions and constant bit lengths of Lemma~\ref{lem:table} are at most $2^{O(k(w+b))}$, which is $2^{o(n)}$. Also the bit length of each $Q_\ell=\ell^{n(R+1)}\Delta^{nR_1}$ is at most $2^{O(n)}$, and the extended Euclidean algorithm supplies B\'ezout coefficients of comparable bit length. All other integer coefficients, such as the threshold and Fourier normalization weights, are available within the same bound. Repeating for every output, candidate cut and database column adds only a factor $2^{O(n)}$ by Section~\ref{sec:communication} and $2^n\ge N$.

\paragraph{From the generator to arithmetic circuits.}
The generator builds gate references rather than expanding the expressions for matrix entries: matrix products and sums are arithmetic operations on those entries, and each previously constructed entry can be reused. In each branch represent $O'$ by its power-basis coordinates. Multiplication is polynomial multiplication reduced by the fixed monic cyclotomic relation; after mapping integers to $F$, the coordinate algebra is $F[Z]/(\Phi_{K_\ell}(Z))$. Its dimension is $\varphi(K_\ell)=2^{O(a)}$. It need not be a field. All needed roots, inverses of roots (positive powers), and table entries are represented by integer-coordinate constants. Generate these constants using additions and subtractions starting from $0$ and $1$ by binary expansion. No inversion gate is used. The construction of state-transition coefficients in the public requests uses Boolean predicates on the received bits; standard Boolean circuits for modular additions, comparisons, finite table lookup and selection are arithmetized using, for instance, $xy$ for AND, $1-x$ for NOT and $x+y-2xy$ for XOR. These gates have their intended values on bits in every field. In particular, integer addressing of the table is performed with bit-valued control information and is never implemented by trying to recognize a field-valued deficit as an integer. The same applies to the client's computation of the queries, cut points and flags and to the second server's reconstruction of the flags. The client can find a cut by checking all candidates against all the layer's scalar masks, and can select a response and terminal character by Boolean control. All such computations and their gate descriptions are polynomial in the lengths of the queries and replies and the public probe dimensions, hence within the claimed uniform bound. The B\'ezout constants have already been absorbed into server replies.

The generators of the two logical answers produce ring-coordinate or integer-coordinate values independent of the database for every column; the final native-field response is obtained by summing their products with the database symbols. The fixed role bit selects between the two padded responses. The client only adds or selects the indicated native-field responses, as prescribed by \eqref{eq:columnidentity}. This produces a single circuit family with the same gate description over every finite field. Both the bit time to generate it and the total number of gates are $2^{O(n)}=N^{O(1)}$. This completes the uniformity part of Theorem~\ref{thm:main}.

\end{document}